\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,booktabs,graphicx,xcolor,microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{tikz}
\hypersetup{pdftitle={Balanced off-diagonal Ramsey multiplicity},pdfsubject={Proposed proofs on the questions of Moss and Noel},pdfauthor={Proofs and People project draft}}
\newcommand{\Klow}{0.10526780}
\newcommand{\Clow}{0.15032479}
\title{Balanced off-diagonal Ramsey multiplicity\\[4pt]\large Results on the questions of Moss and Noel}
\author{Proofs and People project draft}
\date{November 23, 2026}
\begin{document}
\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000038}{\underline{Proofs and People project P000038}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}
For fixed $s\ge3$, let $g_{s,k}$ be the minimum blue $K_k$-density when red $K_s$ is forbidden. We show that the balanced multiplicity of $(K_s,K_k)$ is $(2+o(1))g_{s,k}$, with a quantitative relative error. Recent Ramsey constructions then give $\log c(K_3,K_k)=-k\log k+k\log\log k+O(k)$ and determine the leading logarithmic term for every fixed $s$. For the two small pairs in the original questions we give rational certificates and explicit upper constructions. For the triangle versus four-cycle problem, the minimum blue density at red triangle density $t$ is $1/8-2t/3$ precisely for $0\le t\le 5/72$. At its right endpoint the one-sided slopes are $-2/3$ and $-11/18$, and the unique extremizer is the complement of the closed icosahedral blow-up. Consecutive paths realize every algebraic degree and there are multicolour families with exact values.
\end{abstract}

\section*{Notation and results}
For complementary red and blue graphons $W$ and $1-W$, define
\[
 c_\lambda(F,H)=\min_W\{\lambda t(F,W)+(2-\lambda)t(H,1-W)\},
 \qquad c(F,H)=\max_{0\le\lambda\le2}c_\lambda(F,H).
\]
Here $t(F,W)$ is the probability that all edges of $F$ are red on independent uniform vertex samples, with edges sampled independently given their endpoints. We use the usual cut distance on graphons, under which graphon space is compact and each fixed homomorphism density is continuous \cite[Chapters~8 and~11]{Lovasz}. Thus the displayed minima exist. The numbers below use this normalization throughout. By the dual formulation of Moss and Noel \cite{MN}, $c(F,H)/2$ is the least possible maximum of the two coordinates of a convex combination of feasible density pairs. A convex combination here averages the two density vectors of different colourings. It need not itself be the density vector of a single graphon. The questions are those in Section~6 of \cite{MN}.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Question & Result\\\midrule
6.1, triangle vs. four-clique & $\Klow<c(K_3,K_4)<0.10528811$\\
6.2, triangle vs. four-cycle & $\Clow<c(K_3,C_4)<0.15046822$\\
6.3, triangle vs. growing clique & $c(K_3,K_k)^{1/k}=\Theta(\log k/k)$\\
6.4, algebraicity & All degrees occur. A finite recursive optimum is algebraic.\\
Multicolour extension & Exact clique--edge families and sharp root order for triangles.\\\bottomrule
\end{tabular}
\end{center}
The remaining questions include the exact balanced constants in the first two rows, the limiting factor on the $k$th-root scale in the third, and the existence of a transcendental example in the fourth.
\paragraph{How to read the note.}
The growing-clique results, the two certified numerical intervals, the exact four-cycle boundary, and the algebraicity and matching results can be read independently. An appendix gives the exact certificate outputs and the commands needed to reproduce them.
\paragraph{Provenance.}
Jonathan Noel proposed investigating the questions from his paper with Elena Moss. OpenAI's ChatGPT developed the arguments and computations and wrote this draft. The original questions, prior theorems and constructions are attributed where they enter. The proofs are offered for independent mathematical review.
{\small\tableofcontents}
\clearpage

\section{Cliques of different orders}

Write $g_{s,k}$ for the infimum of $t(K_k,1-W)$ over graphons $W$ satisfying $t(K_s,W)=0$. This is the independent-tuple parameter studied by Sawin, with the indices interchanged in his notation \cite{Erdos,Nikiforov,Sawin}. All logarithms are natural.

\subsection{The triangle versus a growing clique}

For Problem~6.3 of \cite{MN} we obtain
\[
 \log c(K_3,K_k)=-k\log k+k\log\log k+O(k).
\]
More precisely, there is an absolute constant $C$ such that
\[
 \frac{\log k-2-o(1)}{k}
 \ \le\ c(K_3,K_k)^{1/k}\ \le\ C\frac{\log k}{k}.
\]
The upper bound uses the independent-set count of Andrades, Campos and Morris for a triangle-free construction of Hefty, Horn, King and Pfender \cite{ACM,HHKP}. The numerical constant in the lower bound comes from combining a neighbourhood estimate with Shearer's bound.

Indeed, Theorem~1.3 of Andrades, Campos and Morris \cite{ACM} gives, for every $n\ge k^2/\log k$, a triangle-free $n$-vertex graph with at most $2^{O(k)}\binom{pn}{k}$ independent $k$-sets, where $p=(\log k)/k$ (rounding $pn$ is immaterial). For fixed $k$ take $n\to\infty$. The probability of a repeated vertex in a sample of $k$ vertices with replacement is at most $\binom{k}{2}/n$. Thus $g_{3,k}\le (C\log k/k)^k$. Testing every weight on a triangle-free graphon gives $c(K_3,K_k)\le2g_{3,k}$.

For the lower bound it suffices to take weight $1$. Fix $0<\delta<1$, put $L=\log k$ and $u=(L-2-\delta)/k$, and suppose some graphon $W$ has
\[
 a+b<u^k,\qquad a=t(K_3,W),\qquad b=t(K_k,1-W).
\]
Let $p=t(K_2,W)$ and let $d(x)$ be the red degree function. Sample a centre and $k$ leaves. Whenever the star is red, either the leaves form a blue clique or one pair of them makes a red triangle with the centre. Jensen's inequality and a union bound give
\[
 p^k\le\int d(x)^k\,dx\le b+\binom{k}{2}a.
\]
It follows that $p\le u(1+O(L/k))$. Sample a graph from $W$ on
\[
 n=\left\lfloor\frac{k}{eu}\left(1-\frac{\delta}{8L}\right)\right\rfloor
 \quad\text{vertices, and put}\quad
 D=\frac{k}{e}\left(1+\frac{\delta}{4L}\right).
\]
The expected average degree is $(n-1)p$, which is at most $D(1-\delta/(4L))$ for large $k$. The probability of any red triangle is at most $\binom n3 a=o(1/L)$. Markov's inequality therefore gives probability $\Omega_{\delta}(1/L)$ that the sampled graph is triangle-free and has average degree at most $D$.

Shearer's triangle-free independence bound \cite{Shearer} on this event gives
\[
 \alpha(G)\ge n\frac{D\log D-D+1}{(D-1)^2}
 \ge \frac{n(\log D-1)}{D}> k
\]
for sufficiently large $k$. Here Shearer's bound is decreasing as a function of the average degree. For the final strict inequality, the ratio of the last expression to $k$ is $1+5\delta/(8L)+o(1/L)$. Consequently $\binom nk b\ge\Omega_{\delta}(1/L)$. But $\binom nk\le(en/k)^k$, so our choice of $n$ implies
\[
 b\ \ge\ \Omega_{\delta}(1/L)\,u^k
 \left(1-\frac{\delta}{8L}\right)^{-k}>u^k.
\]
This contradiction works for every fixed $\delta>0$, proving the lower bound.

\subsection{Every fixed smaller clique}

For every fixed $s\ge 3$ there are constants $c_s,C_s>0$ such that
\[
 c_s\left(\frac{\log k}{k}\right)^{s-2}
 \ \le\ c(K_s,K_k)^{1/k}\ \le\
 C_s\left(\frac{(\log k)^2}{k}\right)^{s-2}.
\]
In particular, $\log c(K_s,K_k)=-(s-2)k\log k+O_s(k\log\log k)$.

For the lower bound set $R=R(s,k)$. Every coloured sample of $R$ vertices contains a red $K_s$ or a blue $K_k$. Thus
\[
 \binom Rs t(K_s,W)+\binom Rk t(K_k,1-W)\ge1.
\]
For large $k$ the second coefficient is larger, and hence $c_1(K_s,K_k)\ge1/\binom Rk$. Apply the classical bound $R(s,k)=O_s(k^{s-1}/(\log k)^{s-2})$ \cite{AKS,Bradac} and $\binom Rk\le(eR/k)^k$.

For the upper bound put $d=s-1$. Brada\v{c}'s construction and Lemmas~2.11 and~2.12 in \cite{Bradac} give a loopless directed graph $D$ on $N=\Theta_d(q^{2d-1})$ vertices with no transitive tournament of order $s$. Whenever $k\ge C_dq(\log q)^2$, the number of sequences $(v_1,\ldots,v_k)\in V(D)^k$ such that $v_i v_j$ is not an arc for all $i<j$ is at most $(C_d q^d)^k$. The count allows repetitions. Choose a prime power $q\asymp_d k/(\log k)^2$ satisfying this inequality, for instance a suitable power of two. On $V(D)\times[0,1]$, with uniform product measure, make a pair red if the vertex label of the point with smaller real coordinate sends an arc to the other label. A red $K_s$ would give a transitive tournament in $D$. Sorting $k$ independent samples by their real coordinates leaves their labels independent and uniform, so
\[
 g_{s,k}\le\left(\frac{C_dq^d}{N}\right)^k
 \le\bigl(C_s q^{-(s-2)}\bigr)^k.
\]
The inequality $c(K_s,K_k)\le2g_{s,k}$ gives the claim.

\subsection{Several triangle colours}

Normalize the weights in the $r$-colour version to sum to $r$, and denote by $c^{(r)}_k$ the resulting balanced multiplicity for $r-1$ triangles and a final $K_k$. Then for every fixed $r\ge2$,
\[
 \bigl(c^{(r)}_k\bigr)^{1/k}
 =\Theta_r\!\left(\left(\frac{\log k}{k}\right)^{r-1}\right).
\]
The lower bound again uses all weights equal to $1$. Sample $R=R_r(3,\dots,3,k)$ points. The expected total number of the prescribed monochromatic cliques is at least one, so $c^{(r)}_k\ge1/\binom Rk$ for large $k$. Theorem~1.2 of \cite{ACM} gives $R=O_r(k^r/(\log k)^{r-1})$.

For the upper bound take $r-1$ independent coordinates, each carrying a triangle-free graphon with blue $K_k$ density arbitrarily close to $g_{3,k}$. For each pair of points generate the coordinate colours independently, assign it the first coordinate in which it is red, and assign it colour $r$ if all coordinates are blue. Each of the first $r-1$ colours is triangle-free. The probability of a $K_k$ in the last colour is the product of the $r-1$ blue clique densities. Thus $c^{(r)}_k\le r\,g_{3,k}^{\,r-1}$, as required. This product construction is the graphon form of the random-superposition argument used for multicolour Ramsey bounds \cite{AR,Sawin,ACM}.

\section{Comparison with half-multiplicity}

Fix $s\ge3$ and let $k$ tend to infinity. Write $g=g_{s,k}$ for the infimum of $t(K_k,1-W)$ over graphons $W$ satisfying $t(K_s,W)=0$. This is the half-multiplicity parameter originating with Erd\H{o}s and studied by Nikiforov and Sawin \cite{Erdos,Nikiforov,Sawin}, with the two indices ordered here as in $c(K_s,K_k)$. Sampling from a $K_s$-free graphon gives finite $K_s$-free graphs almost surely, and every finite $K_s$-free graph has a $K_s$-free blow-up. Thus the finite and graphon definitions agree, by letting the sample size tend to infinity at fixed $s,k$.

\medskip\noindent\textbf{Theorem.}
There is a constant $C_s$ such that, with
\[
  \varepsilon_k=g^{1/s}\exp\bigl(C_s\sqrt{k}\log k\bigr),
\]
one has $2g(1-\varepsilon_k)\le c(K_s,K_k)\le2g$ for all sufficiently large $k$. Every maximizing weight $\lambda$ in the normalization of Moss and Noel \cite{MN} satisfies $\lambda\le2\varepsilon_k$. In particular the relative error is at most $g^{1/s-o(1)}$.

\medskip\noindent\emph{Proof.}
Write $b_j=t(K_j,1-W)$ and $t=t(K_s,W)$ for an arbitrary graphon $W$. The Ramsey bound $R(s,k)\le\binom{s+k-2}{s-1}$ and a first-moment count in a $K_s$-free graphon give $g\ge1/\binom{R(s,k)}k$. The balanced complete bipartite red graphon gives $g\le 2^{1-k}$. Consequently
\[
  \Omega(k)\le \log(1/g)\le O_s(k\log k).
\]

We first control the densities $b_{k-h}$ that arise when a sample contains repeated vertices. Take $m=\lceil\sqrt{k}\rceil$, let $1\le h\le s$, and suppose $k$ is large enough that $s<m<k$. Put $R=R(s,m)$, $A=\binom Rs$, and $D=\binom Rm$. In any probability space carrying a red graphon $U$, the expected number of a red $K_s$ or a blue $K_m$ on $R$ sampled vertices gives
\[
  1\le A\,t(K_s,U)+D\,t(K_m,1-U).
\]
Sample $k-m$ anchor points. Let $F$ be the product of their pairwise blue edge weights and $M$ the integral of the product of their blue edge weights to a further point. When $M>0$, let $Q$ be the red graphon $W$ on the probability measure obtained by normalizing that product. Multiply the last inequality for $U=Q$ by $FM^m$ and integrate over the anchors. The blue term integrates to $D b_k$. In the red term, $m\ge s$ and every anchor edge weight is at most one, so the integral is at most $A t$. The contribution for $M=0$ is zero. Deleting edges between the last $m-h$ vertices and applying H\"older's inequality now gives
\[
  b_{k-h}\le\int F M^{m-h}
  \le\left(\int F M^m\right)^{1-h/m}
  \le (A t+D b_k)^{1-h/m}.
\]
Since $R\le (m+s)^{s-1}$, we have $\max(A,D)\le\exp(O_s(m\log m))$. Setting $z=g+b_k+t\ge g$ yields the uniform estimate
\begin{equation}
  b_{k-h}\le z\exp\bigl(O_s(\sqrt{k}\log k)\bigr)\qquad(1\le h\le s),
  \label{eq:half-collision-density}
\end{equation}
where we used $z^{1-h/m}\le z g^{-h/m}$ and $\log(1/g)=O_s(k\log k)$.

Sample the graph $G=G(n,W)$ on $n=\lfloor g^{-1/s}\rfloor$ vertices, and let $Z$ count its red $s$-cliques. Delete at most $Z$ vertices, one from each such clique, leaving a $K_s$-free graph on $N$ vertices. Let $B(G)$ be the probability that $k$ independent uniform vertices of $G$, sampled with replacement, span no red edge. The uniform blow-up of the surviving graph gives $B(G)\ge g(N/n)^k$, including the trivial case $N=0$. Since $(N/n)^k\ge 1-kZ/n$ and $\mathbb E Z=\binom ns t$,
\[
  g\le\mathbb E B(G)+k g n^{s-1}t.
\]
When the $k$ sampled labels have $k-h$ distinct values, their supports span no red edge with probability $b_{k-h}$, averaged over $G$. The probability of at least $h$ repetitions is at most $(k^2/n)^h$, by specifying $h$ positions at which an earlier label repeats. Therefore
\[
  \mathbb E B(G)\le b_k+\sum_{h=1}^s (k^2/n)^h b_{k-h}+(k^2/n)^{s+1}.
\]
Apply \eqref{eq:half-collision-density}, use $z\ge g$ for the last term, and note that $g n^{s-1}\le g^{1/s}$. For some constant $C'_s$ we obtain, uniformly in $W$,
\[
  g\le b_k+\delta(g+b_k+t),\qquad
  \delta=g^{1/s}\exp\bigl(C'_s\sqrt{k}\log k\bigr).
\]
For $\lambda=2\delta/(1+2\delta)$ this gives $\lambda t+(2-\lambda)b_k\ge 2g(1-\delta)/(1+2\delta)$. Conversely, restricting to $K_s$-free graphons gives $c_\lambda(K_s,K_k)\le (2-\lambda)g$ for every $\lambda$. Maximizing over $\lambda$ proves both assertions after increasing $C_s$.\hfill$\square$

\subsection*{A sharper lower bound for the normalized triangle case}

We obtain the slightly stronger lower bound
\[
  k\,g_{3,k}^{1/k}\ge\log(k/2)-o(1)
\]
by using the hard-core model. Let $W$ be triangle-free, let $b_j=t(K_j,1-W)$ with $b_0=b_1=1$, and put $u=b_k^{1/k}$. Almost every red neighbourhood has no internal red edges, so its support has measure at most $u$. In particular the essential maximum red degree is at most $u$.

Set $Z(z)=\sum_{j\ge0}b_j z^j/j!$ and let $J$ have probabilities $b_jz^j/(j!Z(z))$. The occupancy and partition function bounds of Davies, Jenssen, Perkins and Roberts \cite[Theorems~3 and~4]{DJPR} give
\[
  \mathbb E J\ge w/u,\qquad \log Z(z)\ge(w^2+2w)/(2u),
  \qquad w e^w=zu.
\]
To see the limit passage, fix $k,z$ and sample triangle-free graphs on $n$ vertices from $W$. With probability tending to one their maximum degree is at most $n(u+o(1))$, by a binomial tail bound conditional on each vertex and a union bound. Take a sequence also converging to $W$ in subgraph densities. At fugacity $z/n$, the $j$th summand in the finite partition function tends to $b_j z^j/j!$ and is bounded above by $z^j/j!$, also allowing passage to the first moment. Apply the cited bounds with $d=\lceil n(u+o(1))\rceil$ and pass to the limit, observing that $d\log(1+z/n)\to uz$.

For $j\ge k$, we have $b_j\le u^j$. Indeed, for a finite graph, project the uniform distribution on its ordered $j$-cliques onto all $k$-subsets of positions. Shearer's entropy inequality \cite{CGFS} gives at most the $j/k$th power of the number of ordered $k$-cliques. Normalizing and passing to the limit gives the assertion. Consequently
\[
  Z(z)(\mathbb E J-k)\le \sum_{j\ge k}j b_jz^j/j!\le uz\exp(uz).
\]
If $ku\le\log(k/2)-\eta$ for some fixed $\eta>0$, choose $w=\log(k/2)-\eta/2$ and $z=we^w/u$. Then $\mathbb E J-k\ge\eta/(2u)$ and $\log Z(z)\ge kw/2$, whereas $uz=(kw/2)e^{-\eta/2}$. Taking logarithms in the last inequality gives a contradiction for all sufficiently large $k$.

Since $c(K_3,K_k)=(2+o(1))g_{3,k}$ and $k g_{3,k}^{1/k}=O(\log k)$, the same additive bound holds for $k c(K_3,K_k)^{1/k}$.

\section{The weight profile and the lower bound for fixed clique order}

\subsection{Weights away from zero}

Fix $s\ge3$, write $g=g_{s,k}$ and let $k\to\infty$. The proof of the half-multiplicity comparison gives a uniform estimate for the whole interval of weights after its initial portion. More precisely, take the quantity $\delta=g^{1/s}\exp(C'_s\sqrt{k}\log k)$ from that proof. Then
\begin{equation}
 (2-\lambda)g\frac{1-\delta}{1+\delta}
 \le c_\lambda(K_s,K_k)\le(2-\lambda)g
 \qquad\left(\frac{2\delta}{1+2\delta}\le\lambda\le2\right).
 \label{eq:uniform-clique-weight}
\end{equation}
Indeed, the estimate $g\le b+\delta(g+b+t)$ there, with $b=t(K_k,1-W)$ and $t=t(K_s,W)$, rearranges to
\[
 b+\frac{\delta}{1+\delta}t\ge\frac{1-\delta}{1+\delta}g.
\]
For the weights in \eqref{eq:uniform-clique-weight}, $(2-\lambda)\delta/(1+\delta)\le\lambda$. Multiply by $2-\lambda$ and minimize over $W$. The reverse bound follows by restricting to $K_s$-free red graphons. In particular, the unweighted sum satisfies $c_1(K_s,K_k)=(1+O(\delta))g$.

There is also a lower bound on each maximizing weight $\lambda_k$. Put $d=s-2$ and $e=\binom s2$. For any fixed $D>2d$, take the constant red graphon of density $p=D\log k/k$. The previously established estimate $\log c(K_s,K_k)=-dk\log k+O_s(k\log\log k)$ gives
\[
 (1-p)^{\binom k2}\le \exp\bigl(-(D/2+o(1))k\log k\bigr)=o(c(K_s,K_k)).
\]
Testing $c_{\lambda_k}$ on this graphon gives $c(K_s,K_k)\le\lambda_k p^e+o(c(K_s,K_k))$. Taking the lower limit for fixed $D$ and then letting $D\downarrow2d$ yields
\[
 \liminf_{k\to\infty}
 \frac{\lambda_k}{c(K_s,K_k)(k/\log k)^e}\ge (2d)^{-e}.
\]

\subsection{A neighbourhood recursion}

Sawin proved a recursion using the neighbourhoods of a $K_s$-free graph \cite[Lemma~5]{Sawin}. Allowing a red $K_s$ term gives the following version for unrestricted graphons. Define
\[
 E_k=\binom k2,\qquad
 u_{s,k}=\inf_W\bigl\{t(K_k,1-W)+E_k t(K_s,W)\bigr\}.
\]
Then $u_{2,k}=1$, by the union bound on the red edges of $k$ sampled vertices and the all-blue example. For $s\ge3$ and $k\ge s+1$,
\begin{equation}
 u_{s,k}\ge\min_{0\le p\le1}\max\bigl\{p^k u_{s-1,k},(1-p)^{k-1}u_{s,k-1}\bigr\}.
 \label{eq:robust-neighbourhood}
\end{equation}
To prove this, fix $W$, let $p=t(K_2,W)$, and abbreviate $b=t(K_k,1-W)$, $t=t(K_s,W)$. For a root $x$ of red degree $D_x>0$, use the probability measure $W(x,y)\,dy/D_x$ and apply the definition of $u_{s-1,k}$ on that space. Multiply by $D_x^k$ and integrate over $x$, taking a zero contribution if $D_x=0$. The integrated blue term is at most $b$, since one can delete all red spokes from the root. The integrated red term is at most $E_k t$, since the $s-1$ red spokes and the red $(s-1)$-clique give a red $K_s$, and the remaining factor $D_x^{k-s+1}$ is at most one. Jensen's inequality gives $b+E_k t\ge p^k u_{s-1,k}$. In the blue neighbourhood of $x$, apply the definition of $u_{s,k-1}$ and multiply by $(1-D_x)^{k-1}$. The integrated blue term is now exactly $b$. Since $k-1\ge s$, dropping the blue spokes and the extra power of $1-D_x$ bounds the integrated red term by $E_{k-1}t\le E_k t$. Jensen gives the second term in \eqref{eq:robust-neighbourhood}.

\medskip\noindent\textbf{Corollary.}
\emph{For each fixed $d=s-2\ge1$,
\[
 k\left(\frac{c(K_s,K_k)^{1/k}}{d!}\right)^{1/d}
 \ge\log k-\left(1-\frac1d\right)\log\log k-O_s(1).
\]
In particular the lower limit of $c(K_s,K_k)^{1/k}/(\log k/k)^{s-2}$ is at least $(s-2)!$.}

\medskip\noindent\emph{Proof.}
Fix $d$ and choose a constant $C>1+\log(d!)$. For $1\le j\le d$ and sufficiently large $k$ set
\[
 L_j(k)=\log k-(1-1/j)\log\log k-C,
 \qquad f_j(k)=\left[j!\left(\frac{L_j(k)}{k}\right)^j\right]^k.
\]
We show successively that $u_{j+2,k}\ge a_j f_j(k)$ for a constant $a_j>0$ and all sufficiently large $k$. For $j=1$, we have $u_{3,k}\ge c_1(K_3,K_k)$, since $E_k\ge1$. Equation~\eqref{eq:uniform-clique-weight} and the hard-core estimate $k g_{3,k}^{1/k}\ge\log(k/2)-o(1)$ give the assertion, since $C>1$.

Suppose $2\le j\le d$ and put $p_k=(f_j(k)/f_{j-1}(k))^{1/k}$. Directly from the definition,
\[
 k p_k=j\frac{L_j(k)^j}{L_{j-1}(k)^{j-1}}
      =j(\log k-\log\log k-C)+o(1).
\]
For the last equality one expands about $\log k$ and uses $j(1-1/j)-(j-1)(1-1/(j-1))=1$; the quadratic error is $O_d((\log\log k)^2/\log k)$. Also,
\[
 \log\frac{f_j(k-1)}{f_j(k)}
   =j(\log k-\log\log k)+j-\log(j!)+o(1).
\]
Indeed, apply the mean value theorem to $x[\log(j!)+j\log L_j(x)-j\log x]$ and use $xL_j'(x)/L_j(x)=o(1)$. Hence $(1-p_k)^{k-1}f_j(k-1)/f_j(k)\to e^{j(1+C)}/j!>1$.

In \eqref{eq:robust-neighbourhood}, if $p\ge p_k$, the first term is at least $a_{j-1}f_j(k)$. If $p<p_k$, the second term propagates $u_{j+2,k-1}\ge a_j f_j(k-1)$ to $u_{j+2,k}\ge a_j f_j(k)$ for all large $k$. Choose $a_j\le a_{j-1}$ sufficiently small to start this induction. The initial quantity $u_{j+2,k}$ is positive by Ramsey counting. Finally $c(K_s,K_k)\ge 2u_{s,k}/(1+E_k)$ by taking red weight $2E_k/(1+E_k)$. The polynomial factor changes the displayed lower bound by $o(1)$ after taking the indicated roots.\hfill$\square$

\section{A fixed non-bipartite graph against a growing clique}

For a fixed graph $F$ with at least one edge, put
\[
 g_F(k)=\inf_{t(F,W)=0}t(K_k,1-W).
\]
The comparison with $g_{K_s}(k)$ extends to any fixed non-bipartite graph. This requires some care when passing from a finite graph to its blow-up.

\medskip\noindent\textbf{Theorem.}
\emph{For each fixed non-bipartite graph $F$, there is a constant $\delta_F>0$ such that, as $k\to\infty$,
\[
 c(F,K_k)=2g_F(k)\bigl(1+O_F(g_F(k)^{\delta_F})\bigr).
\]
In particular, if two fixed non-bipartite graphs admit homomorphisms in both directions, their balanced multiplicity constants against $K_k$ are asymptotically equal.}

\medskip\noindent\emph{Proof.}
Write $h=v(F)$, $D=h^h$, $a=1/(8hD)$ and $c=c(F,K_k)$. Using a graphon with zero $F$-density gives $c\le 2g_F(k)$. The balanced complete bipartite graphon also has zero $F$-density, so $c\le 2^{2-k}$. In particular, for fixed $L$ and $\epsilon>0$, $k^L c^\epsilon=o(1)$.

Write $u=t(F,W)$ and $b_i=t(K_i,1-W)$ for a graphon $W$ attaining the minimum at weight $\lambda=c^a$ on the red term. By the definition of $c$,
\[
 u\le c^{1-a},\qquad b_k\le c/(2-c^a).
\]
We record the estimate on the smaller blue cliques. For fixed $m\ge h$ and $0<j<m$, let $R=R(F,K_m)$. In every probability space with red and blue complementary graphons and respective densities $u',b'_m$, Ramsey counting gives
\[
 \binom{R}{m}b'_m+h!\binom{R}{h}u'\ge 1.
\]
Indeed, one can union-bound over the $\binom Rm$ blue candidates and at most $h!\binom Rh$ labelled red candidates. Choose $k-m$ independent uniform points, let $A$ be the product of their blue edge weights, and let $M$ be the mass of their common blue neighborhood, weighted at $y$ by the product of the $k-m$ blue weights incident with $y$. Apply the last inequality to this neighborhood with its normalized probability measure and integrate against $A M^m$ (a zero mass contributes zero). The integrated blue term is $b_k$. The integrated red term is at most $u$, since after cancellation of the $h$ normalization factors, every extra factor, including $M^{m-h}$, is at most one. Therefore $\mathbb E[A M^m]\le C_{F,m}(b_k+u)$. Dropping the blue edges among the last $m-j$ vertices and applying H\"older gives
\[
 b_{k-j}\le \mathbb E[A M^{m-j}]\le \bigl(C_{F,m}(b_k+u)\bigr)^{1-j/m}.
\]

If $J$ is a loopless homomorphic image of $F$ (meaning the image of a homomorphism, with precisely its image edges), then $F$ is a subgraph of the blow-up $J^{(h)}$ in which every vertex has $h$ clones. Replacing a vertex by $h$ independent twins raises the homomorphism density to at least the $h$th power of its former value: condition on all other vertices and apply Jensen to the common-neighborhood factor, with the product of the remaining edge weights as a subprobability measure. Iterating over the vertices of $J$ gives
\[
 t(F,W)\ge t(J^{(h)},W)\ge t(J,W)^{h^{v(J)}}\ge t(J,W)^D.
\]
Sample the $n$-vertex graph from $W$ with $n=\lceil c^{-2a}\rceil$. The probability it contains any of the finitely many images $J$ as a subgraph is at most
\[
 O_F(n^h u^{1/D})=O_F\bigl(c^{(1-a)/D-2ah}\bigr)=O_F(c^{1/(2D)}).
\]
On the complementary event its balanced blow-up has zero $F$-density: any copy there would induce a homomorphism from $F$ to the sampled graph.

Let $J_0=\lceil1/a\rceil$ and fix $m>4/a+h$. To evaluate the expected blue $K_k$-density in the balanced blow-up of the sample graph, expose the $k$ sampled part indices. If exactly $j$ indices repeat previously seen indices, the conditional expected blue density is $b_{k-j}$, because all within-part edges are blue. At least $j$ repeats have probability at most $(k^2/n)^j$, by a union bound over the times of the repeats. For $1\le j<J_0$ the contribution is
\[
 O_{F,m}\!\left(k^{2j}c^{\,2aj+(1-a)(1-j/m)}\right)=O_F(c^{1+a/2}),
\]
using $1/m<a/4$ and the exponential bound on $c$. The contribution of at least $J_0$ repeats is at most $(k^2/n)^{J_0}=O_F(c^{1+a/2})$. Conditional expectation on samples avoiding all $J$ now yields
\[
 g_F(k)\le \frac{b_k+O_F(c^{1+a/2})}{1-O_F(c^{1/(2D)})}\le\frac c2\bigl(1+O_F(c^{a/2})\bigr).
\]
This and $c\le 2g_F(k)$ prove the estimate. The cloning inequality shows that homomorphically equivalent graphs have the same zero-density graphons and hence the same $g_F(k)$.\hfill$\square$

For instance, every non-bipartite three-colourable graph containing a triangle has the same leading asymptotic as $K_3$. In contrast, if $F$ is bipartite with at least one edge, $t(F,W)=0$ forces $t(K_2,W)=0$ by the same cloning inequality with $J=K_2$, so $g_F(k)=1$ in that case.

\section{Several fixed forbidden graphs}

Let $r\ge2$ be fixed, and let $\mathcal F=(F_1,\ldots,F_{r-1})$ be fixed simple graphs, each with an edge. We denote the last colour by blue. For an $r$-colour graphon $(W_1,\ldots,W_{r-1},B)$, its components are nonnegative and sum to $1$ almost everywhere. Set
\[
 g_{\mathcal F}(k)=\inf\{t(K_k,B):t(F_i,W_i)=0\ \text{for all }i<r\},
 \qquad C_k=c(F_1,\ldots,F_{r-1},K_k),
\]
where the nonnegative weights in the balanced multiplicity sum to $r$. We give a multicolour version of the half-multiplicity comparison and relate its logarithmic exponent to a finite Ramsey problem.

\medskip\noindent\textbf{Theorem.}
\emph{Suppose at least one $F_i$ is non-bipartite. For some $\eta=\eta(\mathcal F)>0$,
\[
 C_k=r\,g_{\mathcal F}(k)\bigl(1+O_{\mathcal F}(g_{\mathcal F}(k)^\eta)\bigr).
\]
For any maximizing weight vector, the sum of the first $r-1$ weights is $O_{\mathcal F}(g_{\mathcal F}(k)^\eta)$.}

\medskip\noindent\emph{Proof.}
Write $g=g_{\mathcal F}(k)$ and $C=C_k$. Testing a weight vector on graphons satisfying all the zero-density conditions gives $C\le rg$ and, more precisely, $c_{\boldsymbol\lambda}\le\lambda_r g$. Colour the crossing edges of a balanced bipartition with a colour whose forbidden graph is non-bipartite, and all the remaining edges blue. This gives $g\le2^{1-k}$. Both $C$ and $g$ are positive by finite Ramsey sampling.

Here are the details needed when sampling an $r$-colour graphon. Put $h=\max_{i<r}v(F_i)$, $D=h^h$ and $a=1/(8hD)$. Choose weights $C^a$ in every colour $i<r$ and $r-(r-1)C^a$ in blue, which are admissible for large $k$. At a minimizing graphon for these weights, let $u=\sum_{i<r}t(F_i,W_i)$ and $b_j=t(K_j,B)$. Then
\[
 u\le C^{1-a},\qquad b_k\le \frac{C}{r-(r-1)C^a}.
\]
For fixed $m\ge h$ and $0<j<m$, the rooted Ramsey estimate from the two-colour proof becomes
\[
 b_{k-j}\le \bigl(A_{\mathcal F,m}(u+b_k)\bigr)^{1-j/m}
\]
with a constant $A_{\mathcal F,m}$. Indeed, use $R=R(F_1,\ldots,F_{r-1},K_m)$ points in the normalized common blue neighbourhood of $k-m$ anchors. The first-moment bound sums the monochromatic candidates in \emph{all} $r$ colours. Multiply by the probability weight of the blue anchor clique and the $m$th power of its common blue-neighbour mass. Upon integration the blue term gives a fixed coefficient times $b_k$; the term for colour $i$ is at most a fixed coefficient times $t(F_i,W_i)$ because $m\ge v(F_i)$. Dropping the edges among $m-j$ remaining points and applying H\"older gives the display.

Sample an edge-coloured graph on $n=\lceil C^{-2a}\rceil$ vertices using the categorical edge distribution of the graphon. For each $i<r$, every loopless homomorphic image $J$ of $F_i$ satisfies $t(J,W_i)^D\le t(F_i,W_i)$ by the cloning inequality proved above. A union bound shows that, with probability $1-O_{\mathcal F}(n^h u^{1/D})=1-O_{\mathcal F}(C^{1/(2D)})$, no such $J$ occurs in its corresponding colour. On this event blow up every vertex into an equal-sized part and give \emph{all within-part pairs the last colour}. A copy of $F_i$ in colour $i<r$ would project to a forbidden homomorphic image. Thus the blow-up satisfies every zero-density condition.

It remains to check its expected blue density before conditioning. With exactly $j$ repeated part indices among the $k$ sampled points, the conditional mean is $b_{k-j}$: only the edges of the complete graph on the distinct labels need to be blue. The probability of at least $j$ repeats is at most $(k^2/n)^j$. Take $J_0=\lceil1/a\rceil$ and a fixed $m>4/a+h$. For $1\le j<J_0$ the corresponding contribution is
\[
 O_{\mathcal F,m}\bigl(k^{2j}C^{2aj+(1-a)(1-j/m)}\bigr)
   =O_{\mathcal F}(C^{1+a/2}).
\]
This uses $1/m<a/4$ and the exponential upper bound on $C$. The tail $j\ge J_0$ is also $O_{\mathcal F}(C^{1+a/2})$. Conditioning on the event above gives
\[
 g\le\frac{b_k+O_{\mathcal F}(C^{1+a/2})}{1-O_{\mathcal F}(C^{1/(2D)})}
 \le \frac Cr\bigl(1+O_{\mathcal F}(C^{a/2})\bigr).
\]
Combine this with $C\le rg$ and, for a maximizing vector, $C\le\lambda_rg$.\hfill$\square$

An immediate consequence concerns extra colours reserved for bipartite graphs. If $F_i$ is bipartite with an edge, $K_2$ is a homomorphic image of $F_i$, so $t(F_i,W_i)=0$ forces $W_i=0$ almost everywhere. Delete all such colours and let $r'$ be the number of remaining colours, including blue. The two zero-density problems have exactly the same feasible graphons after forgetting the zero components. Consequently the balanced multiplicity with all $r$ colours is asymptotic to $r/r'$ times the balanced multiplicity with the remaining $r'$ colours. For example,
\[
 c(K_3,T,K_k)\sim \tfrac32\,c(K_3,K_k)
\]
for every fixed tree $T$ with an edge.

\subsection{The Ramsey exponent}

Let $R_{\mathcal F}^*(k)$ be the least $n$ such that every $r$-colouring of $K_n$ has either a homomorphism from some $F_i$ into colour $i<r$ or a blue $K_k$. For clique targets this is the usual multicolour Ramsey number. Homomorphisms are needed for general $F_i$ because vertices in the same blow-up part may coincide under projection.

\medskip\noindent\textbf{Corollary.}
\emph{Under the hypotheses of the theorem, for either choice of $\operatorname{Lim}$ as $\liminf$ or $\limsup$,
\[
 \operatorname{Lim}_{k\to\infty}
 \frac{-\log C_k}{k\log k}
 =\operatorname{Lim}_{k\to\infty}
 \frac{\log R_{\mathcal F}^*(k)}{\log k}-1.
\]
In particular one normalized exponent converges if and only if the other does.}

\medskip\noindent\emph{Proof.}
Write $R(k)=R_{\mathcal F}^*(k)$. It lies between $k$ and a fixed power of $k$. For the upper bound on $R(k)$, merge the first $r-1$ colours and force a clique of constant size large enough to contain an $F_i$ in its own colour, using the ordinary two-colour Ramsey recursion against $K_k$.

Sample $R(k)$ points in any graphon satisfying all zero-density conditions. Every loopless image $J$ of each $F_i$ also has density zero in colour $i$, by cloning. Hence almost surely there is a blue $K_k$. The first-moment bound gives
\[
 g_{\mathcal F}(k)\ge \binom{R(k)}{k}^{-1}.
\]
Conversely, put $t=\lfloor k/\log k\rfloor$. Choose a colouring witnessing $n=R(t)-1$ and give all within-part pairs in its balanced blow-up the blue colour. No forbidden $F_i$ occurs in its own colour. A blue $k$-tuple must use fewer than $t$ distinct parts, since its distinct parts form a blue clique in the witness. Choose $t$ of the $k$ positions that cover these parts and expose them first. Every remaining position has conditional probability at most $t/n$ to fall in those parts. Thus
\[
 g_{\mathcal F}(k)\le \binom kt (t/n)^{k-t}.
\]
Let $E(k)=\log R(k)/\log k-1$, which is bounded. Taking logarithms in the last two displays and using $\log t/\log k\to1$, $t/k\to0$, gives
\[
 E(t)-o(1)\le \frac{-\log g_{\mathcal F}(k)}{k\log k}\le E(k)+o(1).
\]
The sequence $\lfloor k/\log k\rfloor$ assumes every sufficiently large integer value. Taking lower and upper limits separately proves the result for $g_{\mathcal F}(k)$; the theorem transfers it to $C_k$.\hfill$\square$

For example, when $r-1$ triangle colours precede a final clique, this corollary identifies the exponent $r-1$ directly from the Ramsey growth rate of Andrades, Campos and Morris \cite{ACM}. The independent-set estimates in their construction yield the additional $k\log\log k$ term established earlier.

\section{Certified intervals for the two balanced constants}
\label{sec:cert}
For the two small pairs in Problems~6.1 and~6.2 of \cite{MN} we obtain
\[
  \Klow < c(K_3,K_4)<0.10528811,\qquad
  \Clow < c(K_3,C_4)<0.15046822.
\]
A pair of weighted graphons gives each upper bound. The lower bounds are rational sum-of-squares certificates checked on seven vertices. We describe both parts so the bounds can be reproduced independently.

\paragraph{The normalization.}
The values near $0.052634$ and $0.075159$ in the concluding remarks of \cite{MN}, and the red coefficients printed there, are consistent with weights summing to one. The paper defines their sum to be two. For example, Parczyk, Pokutta, Spiegel and Szab\'o \cite[Theorem~1.4]{PPSS} prove that the value at $\lambda=1$ for $(K_3,K_4)$ is already $689/6561>0.1050$. Thus the two smaller estimates printed in the paper cannot be tight in its stated normalization. Doubling a numerical estimate alone would give no rigorous lower bound.

\paragraph{Upper bounds from two witnesses.}
For a graphon with red and blue copy densities $(x,y)$, its cost is the line $\lambda x+(2-\lambda)y$. Two graphons whose coordinates average to $(v,v)$ in a convex combination give $c\le2v$ for all weights. Equivalently one can intersect their cost lines when one is increasing and the other decreasing.

For the four-clique we start with the 27 parts of the Schl\"afli graphon of \cite{PPSS}, using blue edges for the Schl\"afli graph. Label its lines $E_i$ and $Q_i$ $(1\le i\le6)$ and $L_{ij}$ $(i<j)$. Mark four or five of the $E_i$, and split each marked part into two equal subparts joined by blue; all final parts are red inside. Give the original parts integer masses according to the following table and normalize their sum. A subscript on $E$ or $Q$ means its index is unmarked or marked; on $L$ it counts marked indices.
\begin{center}
\begin{tabular}{crrrrrrr}\toprule
Marked & $E_0$ & $E_1$ & $L_0$ & $L_1$ & $L_2$ & $Q_0$ & $Q_1$\\\midrule
4 & 3233 & 3850 & 3233 & 3486 & 3743 & 4267 & 4004\\
5 & 3140 & 3730 & --- & 3382 & 3628 & 4382 & 4128\\\bottomrule
\end{tabular}
\end{center}
The script \texttt{verify\_k4\_upper.py} defines the base graph by a bilinear form on the line coordinates. It counts red triangles over ordered triples of final parts, allowing repeats, and blue four-cliques over four distinct parts. The cost lines intersect at $\lambda=1.0420458010\ldots$, giving the upper bound $0.105288109252618\ldots$.

For the four-cycle, a simpler construction already gives $c(K_3,C_4)<0.150476364$. Take an equal 12-part blow-up of the icosahedral graph. Its edges and its diagonal blocks are blue. Choose four vertex-disjoint triangular faces that cover its vertices, as specified in \texttt{verify\_c4\_upper.py}. In each face change its three edge blocks to red weight $z$. The red triangle and blue four-cycle densities are
\[
 x(z)=\frac{z^3+12z+5}{72},\qquad
 y(z)=\frac{3z^4-16z^3+54z^2-88z+68}{864}.
\]
Taking $z=34758924081/10^{12}$ and bounding $c$ by $2\max(x,y)$ suffices. The unperturbed closed icosahedral blow-up also occurs in Linz's spectral construction \cite{Linz}. The slightly stronger bound above uses a mixture of two rational 36-part refinements. The script lists their block weights and part masses and computes both coordinates exactly by matrix multiplication. In particular, if $m_i$ are normalized part masses and $A$ is the red matrix, the blue four-cycle density is
\[
 \sum_{i,j}m_i m_j\left(\sum_h m_h(1-A_{ih})(1-A_{jh})\right)^2.
\]

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{Witness_Figure.png}
\caption{The 12-class construction for $(K_3,C_4)$. In the unfolded icosahedron, repeated labels represent the same vertex. The four shaded faces partition the twelve vertices, so their boundaries consist of twelve distinct edges. The matrix groups the vertices by these four faces. Each row and column has mass $1/12$. At $z=0$ the blue cells are precisely the diagonal and the icosahedral edges. Increasing $z$ changes only the two symmetric cells for each selected edge.}
\label{fig:icosahedral-witness}
\end{figure}

The same witnesses also localize the maximizing weights. A maximizing weight must put every witness's line above the corresponding certified lower bound. The unmodified Schl\"afli blow-up gives $\lambda>1.03391$ for $(K_3,K_4)$. Marking all six $E_i$ and using original masses $365,351,425$ for $E,L,Q$ gives $\lambda<1.05209$. For $(K_3,C_4)$ use the two icosahedral graphons with $z=789/10000$ and $z=0$. The resulting interval is $0.71228<\lambda<0.76493$. The two upper-bound scripts check these implications with rational arithmetic.

\paragraph{Seven-vertex lower certificates.}
We use the flag-algebra method of Razborov \cite{Razborov}, in its elementary conditional-square form used in \cite{MN,PPSS}. Sample seven labelled vertices from a graphon and let $J$ be the resulting red graph. With $k\in\{1,3,5\}$ labelled roots, split the other vertices into two groups of $(7-k)/2$. Each group together with the roots induces a flag. Its ID records its edges up to permutation of the vertices in that group, keeping its roots labelled. Fix a red graph $T$ on the roots, a vector $v$ of rational numbers indexed by flags, and denote the two flag IDs by $A,B$. Then
\[
 \mathbb E\big[\mathbf 1_{\{J[1,k]=T\}}v_Av_B\big]\ge0.
\]
Indeed, conditional on the root points and their sampled edges, the two flags are independent with identical distributions. The display is the expectation of a conditional square with a nonnegative multiplier.

The file \texttt{flag\_squares.json} contains the red coefficient and the integer rows of square factors for each root type and each objective. Divide every entry, including the red coefficient, by its stored common denominator $10^8$. For a labelled host $J$ the verifier starts with $\lambda$ times the indicator of a red triangle on the first three vertices, plus $2-\lambda$ times the indicator of the required blue four-vertex graph on the first four vertices (only the required edges are tested). It subtracts the corresponding products of row entries from each square, and averages the result over the labellings of $J$. The minimum of these averages over all 1,044 isomorphism types is a lower bound for the objective on every graphon. The verifier generates all types itself using adjacent transpositions and evaluates every residual with integers. Its only division is for the final orbit averages. The decimal endpoints displayed above are rounded outwards.

To find the certificates numerically, we optimized over distributions on seven-vertex hosts subject to positive semidefiniteness of all the flag matrices just described. The two expected copy densities, multiplied by two, were bounded by a common variable to be minimized. We used alternating direction updates, projecting the flag blocks onto the positive semidefinite cone by eigendecomposition. We extracted dual square factors, rescaled the resulting rank-one squares by a linear program to improve the worst residual, rounded their entries to integer multiples of $10^{-8}$ and tested their host residuals anew. Validity of the rational certificates requires no convergence claim about this numerical search.

\subsection{An exact interval around the unweighted four-clique problem}
There is $\eta>0$ such that
\[
 c_\lambda(K_3,K_4)=\lambda\frac{41}{729}+(2-\lambda)\frac{320}{6561}
 \qquad (|\lambda-1|<\eta).
\]
This two-sided statement uses the perfect Schl\"afli stability theorem of \cite{PPSS}. They also proved, by a differently weighted certificate, that the boundary has a corner at the Schl\"afli point. Here the claim is that the weight $1$ lies in the interior of its interval of optimality.

Write $f=x+y$ and $q=x-y$ for the sum and difference of the two densities, and let $S$ be the balanced Schl\"afli graphon. Perfect stability gives the following for each $W$: there is a possibly unbalanced Schl\"afli blow-up $B$ for which both $|q(W)-q(B)|$ and $|f(W)-f(B)|$ are at most $C(f(W)-f(S))$. Indeed, approximate $W$ by finite graphs. The finite theorem bounds the normalized number of edge edits to a blow-up by a constant times the excess in the finite objective. Editing a fraction $\epsilon$ of the pairs changes each fixed subgraph density by $O(\epsilon)$. Pass to a subsequence on which the 27 part proportions converge.

It remains to show $|q(B)-q(S)|\le C'(f(B)-f(S))$ within this family. Let $A$ be the adjacency matrix of the blue Schl\"afli graph, $J$ the all-ones matrix, and $R=J-A$. Both $f$ and $q$ are polynomials in the 27 part masses. Their gradients at the uniform vector are constant by vertex transitivity. At the uniform vector the Hessian of $f$ is
\[
 \frac{16}{9}I+\frac23 J+\frac{26}{81}A.
\]
For the triangle term an entry of the Hessian is $6R_{ij}(R^2)_{ij}/27$. For the four-clique term it is $12A_{ij}$ times the count of ordered adjacent pairs in the common blue neighbourhood of $i,j$, divided by $27^2$. On a blue edge that count is $60$; the triangle Hessian counts use $(R^2)_{ii}=11$ and $(R^2)_{ij}=3$ for distinct nonadjacent vertices. These finite counts can also be obtained directly from the coordinate construction. The Schl\"afli graph is strongly regular with parameters $(27,16,10,8)$, so its least eigenvalue is $-2$. The Hessian is positive definite on the tangent hyperplane. Taylor expansion proves the desired inequality near the uniform vector; uniqueness of the balanced optimum from \cite{PPSS} and compactness of the simplex extend it everywhere.

Consequently $|q(W)-q(S)|\le C''(f(W)-f(S))$ holds for every graphon. Adding $(\lambda-1)q$ to $f$ preserves the minimizer whenever $|\lambda-1|<1/C''$, which proves the formula.

\subsection*{A consequence of the existing half-multiplicity certificates}
The finite flag certificates of Das, Huang, Ma, Naves and Sudakov~\cite[Sections 4.1 and 5.1]{DHMNS} also yield exact endpoint intervals for the original triangle--four-clique weight function:
\[
 c_\lambda(K_3,K_4)=
 \begin{cases}
  \lambda/9 & \text{for all sufficiently small }\lambda\ge0,\\
  3(2-\lambda)/25 & \text{for all }\lambda\le2\text{ sufficiently close to }2.
 \end{cases}
\]
This follows by a general finite-certificate argument. Suppose that, on the $m$-vertex hosts with no blue copy of $H$, an exact flag certificate for $t(F,W)\geq g$ is given by a sum $S$ of positive semidefinite flag forms. Increase $m$ if necessary to accommodate $H$. Extend each flag matrix to the unrestricted universe by assigning zero to the additional rows and columns. Its form stays nonnegative. In the $m$-vertex expansion of $t(F,W)-S$, write $a_J$ for the coefficient of each host $J$. These coefficients are at least $g$ on the original hosts. All other hosts have strictly positive blue injective $H$-density $h_J$. Thus $a_J+K h_J\geq g$ for every host with
\[
 K=\max\bigl(\{0\}\cup\{(g-a_J)/h_J:h_J>0\}\bigr).
\]
Taking expectations gives $t(F,W)+K t(H,1-W)\geq g$. Apply this in both colour orders using the two published certificates, then use the extremal blue-$H$-free examples for equality.

\subsection{Fractional pairs in a four-clique minimizer}
Let $W$ minimize the $(K_3,K_4)$ objective at weight $\lambda$, put
$B=1-W$, and let $D=\mathbf1_{\{0<W<1\}}$. For every $\lambda\in[0,2]$,
\[
 t(K_4,D)=0,\qquad \int D\leq 2/3 .
\]
Moreover, for $0<\lambda<2$ and almost every triple $(x_1,x_2,x_3)$
with $D_{12}D_{23}D_{31}=1$,
\begin{equation}\label{eq:fractional-clique-root}
 \int_0^1 B(x_1,z)B(x_2,z)B(x_3,z)\,dz=\frac{\lambda}{4(2-\lambda)} .
\end{equation}
In particular the fractional pairs are triangle-free for $8/5\leq
\lambda\leq2$, and then $\int D\leq1/2$.

\paragraph{Excluding a fractional four-clique.}
We localize the tensor perturbation of Behague, Morrison and Noel,
which uses a kernel of Jagger, \v S\v tov\'{\i}\v cek and Thomason.\footnote{C. Jagger, P. \v S\v tov\'{\i}\v cek and A. Thomason, \href{https://doi.org/10.1007/BF01300130}{\emph{Multiplicities of subgraphs}}, Combinatorica 16 (1996), 123--141. N.
Behague, N. Morrison and J.~A. Noel, \emph{Common pairs of graphs},
Combin. Probab. Comput. 34 (2025), 649--670,
\href{https://doi.org/10.1017/S0963548325000094}{doi:10.1017/S0963548325000094},
Section~4. Their Theorem~1.11 rules out constant minimizers when one
target contains a four-clique. Here the perturbation is restricted
to the fractional support of an arbitrary minimizer.}
On a uniform four-point space put $K(i,j)=1$ when $i=j$ and $-1$
otherwise. The needed finite moments are
\[
\begin{array}{c|rrrrrrrrrr}
 F& K_2&P_3&2K_2&K_3&P_4&K_{1,3}&C_4&\text{paw}&K_4-e&K_4\\ \hline
 t(F,K)&-1/2&1/4&1/4&1/4&-1/8&-1/8&1/4&-1/8&1/4&-1/2 .
\end{array}
\]
Each entry follows by summing $(-1)^{|\{ij\in E(F):s_i\ne s_j\}|}$
over all $s\in\{1,2,3,4\}^{V(F)}$ and dividing by $4^{v(F)}$.
In particular every proper subgraph of $K_4$ with at least two edges
has absolute moment at most $1/4$.

Fix $0<\epsilon<1/2$ and $P=\mathbf1_{\{\epsilon\leq W\leq1-\epsilon\}}$.
On the product of the original space with $m$ independent uniform
four-point coordinates perturb $W$ by
$\epsilon P(x,y)\prod_{\ell=1}^m K(s_\ell,t_\ell)$.
The new kernel takes values in $[0,1]$. When the red and blue
objectives are expanded over their subsets of perturbed edges, each
term factors into an integral on the original vertices times
$t(F,K)^m$, where $F$ contains just the perturbed edges. The sum of
the one-edge terms is zero: it is a scalar multiple of the first
derivative for $W+uP$ at $u=0$, where either sign of $u$ is feasible.
Take $m$ odd. The six-edge term is
$-(2-\lambda)\epsilon^6t(K_4,P)2^{-m}$. All other terms with at least
two edges together have absolute value $O(4^{-m})$ by the table.
Optimality and then $m\to\infty$ force $t(K_4,P)=0$ provided
$\lambda<2$. Let $\epsilon\downarrow0$. At $\lambda=2$ the red
graphon itself has triangle density zero, which also gives the claim.
The measure bound follows by Tur\'an's theorem applied to samples of $D$.

\paragraph{Triangles in the fractional support.}
Write $b=2-\lambda>0$. For any bounded symmetric $U$ supported on
$\{\epsilon\leq W\leq1-\epsilon\}$, lift to independent fair signs
and replace $W(x,y)$ by $W(x,y)+u s_xs_y U(x,y)$. Both signs of
sufficiently small $u$ are feasible. Only perturbed edge sets of even
degree at every vertex survive the average over signs. On four vertices
these are the empty set, a triangle and a four-cycle. With
$g(x_1,x_2,x_3)=\int B(x_1,z)B(x_2,z)B(x_3,z)\,dz$, the change is
exactly
\[
 u^3\!\int U_{12}U_{23}U_{31}(\lambda-4b g)
 \;+\;3bu^4\!\int U_{12}U_{23}U_{34}U_{41} B_{13}B_{24}.
\]
The cubic coefficient vanishes and the quartic coefficient is
nonnegative. Take three pairwise disjoint measurable sets and let $U$
be $P$ on the three pairs between different sets and zero elsewhere.
The cubic identity says that the integral of
$P_{12}P_{23}P_{31}(\lambda-4bg)$ over their Cartesian product is
zero. Rectangles whose coordinates lie in distinct dyadic intervals
test the integrand off the coordinate diagonals. These diagonals are
null, so the integrand vanishes almost everywhere. Letting
$\epsilon\downarrow0$ gives~\eqref{eq:fractional-clique-root}.
The right-hand side exceeds one when $\lambda>8/5$. At $\lambda=8/5$
it equals one, forcing each of the three blue degrees to equal one.
Almost every point of blue degree one has zero fractional degree, so
such triples again have measure zero. Mantel's theorem yields the
claimed measure bound.

\paragraph{Extension to other targets.}
The same tensor argument gives the following version for a positive
weighted sum of red and blue graph densities. For any target $H$ with
positive weight and specified four-clique $Q\subseteq H$, the integral
obtained by requiring its six $Q$-edges to lie in $D$ and weighting the
remaining edges by their target colour is zero. To see this, additionally
restrict the perturbation to pairs for which both auxiliary vertices lie
in a set of small measure $\rho$ in a fresh independent coordinate. A
term on $j$ nonisolated vertices gains the factor $\rho^j$. The cited
kernel lemma gives $|t(F,K)|\leq1/2$ for every nonempty simple $F$.
For fixed $\epsilon$, the terms on five or more vertices are therefore
$O(\rho^5 2^{-m})$ in total. Every term whose nonisolated graph is
$K_4$ has nonpositive sign for odd $m$, for either target colour, since
six is even. Their sum is $-A\rho^4 2^{-m}$, where $A$ is the sum of
their nonnegative weighted mixed densities times $\epsilon^6$.
All other multiple-edge terms on at most four vertices are $O(4^{-m})$.
If $A>0$, first choose $\rho$ small and then $m$ large to contradict
optimality. Thus every summand is zero. Taking
$\epsilon\downarrow0$ proves the assertion. In particular $t(H,D)=0$:
on $\{D_{ij}=1:ij\in E(H)\}$ all the remaining edge weights are
strictly positive.

\section{The triangle versus the four-cycle}
Write $T=t(K_3,W)$, $C_b=t(C_4,1-W)$, and $b=2-\lambda$. We use the normalization $c_\lambda=\min_W(\lambda T+b C_b)$ of Moss and Noel~\cite{MN}.

\subsection{An exact interval of the density boundary}

For every $0\leq t\leq 5/72$,
\begin{equation}\label{eq:c4-boundary}
  \min\{t(C_4,1-W): t(K_3,W)=t\}=\frac18-\frac23 t.
\end{equation}
In fact, the supporting inequality $C_b+\frac23 T\geq\frac18$ follows from an identity on four vertices. Write $d(x)=\int W(x,z)\,dz$, $S=d(x)+d(y)-1$, $D=d(x)-d(y)$, and $P(H)$ for the probability that a four-vertex graph sampled from $W$ is isomorphic to $H$. Then
\begin{align*}
 C_b+\frac23T-\frac18
 &=\int_{[0,1]^2}\left[\left(\frac78-\frac{W(x,y)}2\right)S^2
        +\left(\frac18+\frac{W(x,y)}2\right)D^2\right]\,dx\,dy\\
 &\qquad+\frac16\bigl(P(K_3\sqcup K_1)+P(2K_2)+P(K_4)\bigr).
\end{align*}
To verify the identity, put $p=\int W$, $s=\int d^2$, and $h=\int W(x,y)d(x)d(y)\,dx\,dy$. The integral on the right expands to $4s+\tfrac32p^2-4p+\tfrac78-2h$. Inclusion--exclusion on the edges of $C_4$ gives $C_b=1-4p+4s+2p^2-4h+t(C_4,W)$. Six times the remaining difference is $4T+3p^2-12h+6t(C_4,W)$. On an induced sample of size four this is the expectation of the number of triangles plus the number of perfect matchings minus the number of undirected spanning paths plus twice the number of four-cycles. On the eleven graphs of order four this expression is one for $K_3\sqcup K_1$, $2K_2$ and $K_4$, and zero in all eight other cases. This proves the identity. In particular, equality holds precisely when $W$ has degree $1/2$ almost everywhere and all three indicated induced densities vanish.

We determine the largest possible $T$ in the equality case and realize the entire segment. For a graphon $U$, write $o(U)$ for the probability that a random triple induces an odd number of edges. Direct expansion gives $o(U)=3t(K_2,U)-6t(P_3,U)+4t(K_3,U)$, where $P_3$ has two edges. In particular $o(W)=4T$ whenever $d=1/2$ almost everywhere. Seidel switching on a set of vertices means reversing adjacency across its cut. It preserves the parity of each triple and permutes the three forbidden four-vertex graphs amongst themselves. Indeed, these three form the entire switching class of $K_4$.

The triples of odd parity form a 3-uniform hypergraph in which each quadruple contains zero or two edges: the number is even for every graph, and four odd triples on a quadruple characterize the switching class of $K_4$. Frankl and F\H{u}redi~\cite{FF84} classified precisely these 3-graphs and proved that their maximum asymptotic edge density is $5/18$. Applying their result to finite samples gives $4T\leq5/18$. We give the graph formulation of this argument below, including a direct proof of the density bound.

To see why the endpoint is forced, sample any $n\geq4$ vertices from an equality graphon. Almost surely the resulting graph $G$ has none of the three forbidden induced subgraphs. Choose a vertex $v$ and switch on its neighbourhood. In the resulting graph $J$ the vertex $v$ is isolated, so $J$ must be triangle-free, as a triangle with $v$ would give a forbidden graph. Also $J$ is induced-$2K_2$-free. It has at most one component containing an edge. There are two possibilities:
\begin{itemize}
\item If $J$ is bipartite, the neighbourhoods on each side are linearly ordered by inclusion; two incomparable neighbourhoods would give an induced $2K_2$. Sort each side, including any isolated vertices, so that the adjacency region of its uniform graphon is a downwards-closed set $D\subset[0,a]\times[0,b]$ in coordinates of the original vertex masses. Let $f(x)$ and $g(y)$ be its vertical and horizontal section lengths. Since a triangle is impossible,
\[
 o(J)=6\left(|D|-\int f^2-\int g^2\right)
 =6\int_D(1-2x-2y)\,dx\,dy\leq\frac14.
\]
The last bound integrates the positive part over the entire first quadrant.
\item If $J$ is nonbipartite, its shortest odd cycle is an induced $C_5$, since a longer induced odd cycle contains an induced $2K_2$. Write its vertices $c_0,\ldots,c_4$ cyclically. Each other vertex has at most two cycle neighbours, by triangle-freeness. A vertex adjacent only to $c_i$ forms an induced $2K_2$ with $c_i,c_{i+2},c_{i+3}$. A vertex with zero cycle neighbours is isolated: a putative neighbour misses both ends of some cycle edge, giving an induced $2K_2$. Every remaining vertex, including the cycle vertices, therefore has cycle neighbourhood $\{c_{i-1},c_{i+1}\}$ for some $i$. Vertices of the same or nonconsecutive types share a cycle neighbour and are nonadjacent. For two consecutive types $i,i+1$, a missing edge would give an induced $2K_2$ with $c_{i-1}$ and $c_{i+2}$. Thus $J$ is an independent blow-up of $C_5\sqcup K_1$.
\end{itemize}

For the latter graph use weights $w_0,\ldots,w_5$ summing to one on the five cycle vertices and the isolated type. Write $\mathcal F$ for the ten triples of distinct types spanning one edge. Then $o(J)=6L$, where $L=\sum_{ijk\in\mathcal F} w_iw_jw_k$. Every pair belongs to exactly two members of $\mathcal F$. At a maximum in the open simplex every partial derivative equals $3L$, by the Lagrange multiplier rule and Euler's identity. Summing the derivatives gives $18L=2\sum_{i<j}w_iw_j\leq5/6$, so $L\leq5/108$, with equality precisely at the uniform vector. To check the boundary, deleting a type leaves a triple system whose codegrees are two on a five-cycle and one elsewhere. Indeed the link of any type in $\mathcal F$ is a two-regular simple graph on five vertices, hence is a five-cycle. At an interior maximum on this five-vertex face,
\[
 15L=\sum_{i<j}w_iw_j+\sum_{ij\in C_5}w_iw_j
 \leq\frac25+\frac14.
\]
For the second bound, if two nonadjacent vertices have positive weights, moving their total weight onto the one with larger weighted neighbourhood cannot decrease the quadratic objective. Iteration leaves a clique, giving the bound $1/4$. On four or fewer types there are at most two odd triples: four odd triples would be a switching of $K_4$, and their number is even. Two triples share a pair, so $L\leq1/27$ by AM--GM. This proves $o(J)\leq5/18$ for all weights.

Sampling three times with replacement from $J$ counts repeated vertices, which always have even edge count. For a triple of distinct sampled vertices the difference in odd-triple probability is therefore $O(1/n)$. Switching preserved every triple's parity. Taking expectations and then $n\to\infty$ gives $o(W)\leq5/18$, hence $T\leq5/72$.

Conversely, start with any independent blow-up $H$ of $C_5\sqcup K_1$. Independently equip each vertex with a uniform sign in a second coordinate, and switch on the negative sign. Each resulting graphon $W$ is regular of degree $1/2$, and it avoids the three induced subgraphs because $H$ does. Moreover $T=o(H)/4$. Concentrating all the weight on the isolated type gives $T=0$, and equal weights on the six types give $T=5/72$. Linear interpolation of the weights gives every intermediate triangle density by continuity. This proves~\eqref{eq:c4-boundary}. The line is strict at every larger feasible $t$ by attainment of the constrained minimum and the equality characterization above.

\begin{figure}[htbp]
\centering\includegraphics[width=.96\linewidth]{Boundary_Figure.png}
\caption{The two endpoint graphons and the segment they delimit. Dark blocks are red and light blocks are blue. Varying the six base masses in the second graphon realizes every point of the segment.}
\end{figure}

\subsection{A circle construction at the breakpoint}

The equality face at $\lambda=4/5$ also contains extremizers of infinite rank. This construction corresponds to the circle alternative in the classification of Frankl and F\H{u}redi~\cite{FF84}. Equip $\mathbb R/\mathbb Z$ with an atomless probability measure $\mu$ invariant under translation by $1/2$. Colour a pair blue when its circular distance is at most $1/4$. Every semicircle has mass $1/2$ and hence the blue and red graphons both have degree $1/2$ everywhere. Almost surely, four sampled points are distinct and no pair has distance exactly $1/4$ or $1/2$. A blue neighbourhood is the union of two cliques, one on each side of its centre, which excludes an induced blue claw. Also, the blue common neighbours of a nonadjacent pair lie in a single arc of length less than $1/4$, which excludes an induced blue $C_4$. Finally four independent points would have each of their four cyclic gaps greater than $1/4$, which is impossible. The corresponding three forbidden induced red graphs are $K_3\sqcup K_1$, $2K_2$ and $K_4$, so the four-vertex identity gives equality.

For Lebesgue measure, the blue triangle density is $3/16$. Given its first point, the other two must both fall in its semicircle of neighbours, and two independent uniform points in this semicircle lie within $1/4$ of each other with probability $3/4$. Thus $(T,C_b)=(1/16,1/12)$, using the degree-$1/2$ identity $t(K_3,W)+t(K_3,1-W)=1/4$. The blue operator has eigenvalue $\sin(\pi k/2)/(\pi k)$ on the Fourier mode of each nonzero integer frequency $k$, so it has infinite rank and cannot be weakly isomorphic to a finite-step graphon. An atomless half-turn-invariant measure concentrated in two antipodal arcs of length less than $1/4$ gives $(T,C_b)=(0,1/8)$. Convexly interpolating this measure with Lebesgue measure preserves the equality condition and makes $T$ a continuous function of the interpolation parameter, realizing the whole subsegment $0\le T\le1/16$ by the circle construction.

\subsection{The terminal interval of weights}

The balanced complete bipartite red graphon minimizes $\lambda T+b C_b$ exactly for $4/5\leq\lambda\leq 2$. Throughout this interval,
\[
 c_\lambda(K_3,C_4)=\frac{2-\lambda}{8}.
\]
Indeed, $\lambda T+b C_b\geq b/8+(\lambda-2b/3)T$, giving the claim when $\lambda\geq4/5$. For $4/5<\lambda<2$, equality forces $T=0$ and degree $1/2$ almost everywhere. The equality case of Mantel's theorem gives the balanced complete bipartite graphon, uniquely up to weak isomorphism. For completeness, if $x$ is a typical vertex, its positive neighbourhood $N$ is independent and has measure at least $1/2$. Each typical point of $N$ has degree $1/2$ entirely outside $N$, so $N$ has measure exactly $1/2$ and all edges across the cut are present. Regularity then precludes any edge outside $N$. At $\lambda=4/5$ all equality cases are described by the four-vertex identity, and at $\lambda=2$ they are exactly the triangle-free graphons. For $\lambda<4/5$, perturb the bipartite graphon by assigning value $\varepsilon$ on both diagonal blocks. The derivatives of $T$ and $C_b$ at $\varepsilon=0$ are $3/4$ and $-1/2$, respectively. The derivative of the objective is $(5\lambda-4)/4<0$.

At the breakpoint $\lambda=4/5$ the left derivative of $c_\lambda$ is $-1/108$, while the right derivative is $-1/8$. Indeed the left derivative of the lower envelope of a compact family of affine functions is the largest slope among the active functions; this follows by taking minimizers as $\lambda$ approaches the breakpoint from below and passing to a convergent subsequence. Here the active slopes are $T-C_b=5T/3-1/8$ with $0\leq T\leq5/72$. In particular $c(K_3,C_4)>3/20$.

\subsection{An exact interval immediately below the breakpoint}

Let $H=C_5\sqcup K_1$ with adjacency matrix $A$. Index twelve classes by a
vertex of $H$ and a sign. Write $R$ for the symmetric zero--one matrix
\[
 R=\begin{pmatrix} A&J-A\\J-A&A\end{pmatrix},
\]
where $J$ has order six and every entry equal to one. Let $W_*$ have
matrix $R$ and all class masses $1/12$. There exists $\eta>0$ such that
for $4/5-\eta<\lambda<4/5$ the graphon $W_*$ is the unique
$\lambda$-optimal graphon up to weak isomorphism. In particular,
\[
 c_\lambda(K_3,C_4)=\frac{17-\lambda}{108}.
\]
The proof gives no numerical value for $\eta$.

First, $W_*$ is the unique graphon with $T=5/72$ attaining equality
in the supporting four-vertex inequality. To see this, sample an infinite
sequence of vertices and edges from such a graphon $U$. Almost surely the
graphs $G_n$ on the first $n$ sampled vertices converge to $U$ in cut
distance, and their odd-triple probabilities converge to $5/18$.
By the finite classification in the density-boundary proof, for every
sufficiently large $n$, $G_n$ is a switching of a blow-up of $H$:
the alternative has odd-triple probability at most $1/4+O(1/n)$.
Keeping track of the switching sign represents $G_n$ as a blow-up of
$R$. The twelve mass coordinates belong to a compact simplex. Any
subsequential limit of the coordinates represents $U$ up to weak
isomorphism, since varying them continuously varies this finite step
graphon in cut distance. Write $s_i$ for the total mass of the two
parts over $i$ and $r_i$ for their mass difference. Equality
$6L(s)=5/18$ forces every $s_i=1/6$ by the preceding optimization.
For $M=J-2A$, the degree on the part $(i,\sigma)$ is
$(1-\sigma(Mr)_i)/2$. At least one of the two parts over each $i$ has
positive mass, so degree $1/2$ gives $Mr=0$. Direct multiplication gives
$(M-I_6)^2=5I_6$, hence $r=0$. This proves uniqueness.

Now take any sequence $\lambda\uparrow4/5$ from below and a minimizing
graphon $W$ for each $\lambda$. Set $b=2-\lambda$,
$\delta=2b/3-\lambda$, and $I=C_b+2T/3-1/8$. Comparison with $W_*$
gives
\[
 0\leq b I(W)\leq\delta\big(T(W)-5/72\big).
\]
Each cut-limit therefore has $I=0$ and $T\geq5/72$. The preceding
uniqueness implies that $W$ tends to $W_*$ in cut distance. After
relabeling, partition into twelve sets $V_i$ of measure $1/12$ so that
$W$ tends to $W_*$ in $L^1$. Indeed the difference on each of the
144 blocks has one sign, and its block integral is controlled by the
cut norm.

We upgrade this convergence to uniform estimates on almost every row. This localization by vertex profiles and first variations parallels the argument for the five-part pentagon in the companion draft on the triangle--four-clique boundary \cite{Companion}. Here the four-vertex identity and the classification of switching extensions supply the required rigidity.
Put $\lambda_0=4/5$, $b_0=6/5$. For $a\in[0,1]^{12}$, let $h(a)$ be
the sum of $3\lambda_0$ times the rooted red triangle density and $4b_0$
times the rooted blue $C_4$ density for a new root whose red connection
probabilities to the twelve classes of $W_*$ are $a_i$. Other vertices
are independently sampled from $W_*$. Write
$h_*=3\lambda_0 T(W_*)+4b_0 C_b(W_*)$.

We claim $h(a)\geq h_*$, with equality exactly at the twelve rows of $R$.
Insert a new class of mass $u$, shrinking the old masses proportionally,
and use the connection probabilities $a$. The edge probability inside
the new class may be chosen arbitrarily. Differentiation of the weighted
objective at $u=0$ gives $h(a)-h_*$. Nonnegativity follows from
optimality of $W_*$ at $\lambda_0$. Moreover the four-vertex identity
bounds this derivative below by $4b_0/6$ times the probability that a
new root and three independently sampled old vertices induce one of the
three forbidden graphs. Indeed the objective gap is $b_0 I$ and the
contribution from samples with exactly one new vertex has factor
$4u(1-u)^3$. Thus equality forces this rooted forbidden probability to
vanish.

Take one old representative of each of the twelve classes, with mutual
edges prescribed by $R$. Give the new vertex independently sampled
Bernoulli adjacencies of parameters $a_i$ to these representatives.
Vanishing of the rooted forbidden probability ensures that almost
surely this thirteen-vertex graph avoids all three forbidden graphs:
every triple of distinct prescribed old types occurs with positive
probability in the test above. Undo the original switching on the
twelve representatives. Choose the switching sign for the new vertex
so that it is nonadjacent to the positive representative of the
isolated vertex of $H$. This representative is now isolated in the
thirteen-vertex graph. The switched graph is consequently triangle-free
and induced-$2K_2$-free, contains the original induced five-cycle, and
contains two old representatives of each of the six original types.
The five-cycle classification above forces the new vertex to be
isolated or to have exactly the adjacencies of a cycle type. Undoing
this switching shows that its binary adjacency vector before switching
was one of the twelve rows of $R$. Any two different rows of $R$ differ
in at least four coordinates, by direct inspection of $A$. A product
of independent Bernoulli coordinates supported on these rows must be a
point mass: any nonconstant coordinate would give two support points
differing only in that coordinate. Conversely a clone of an old row
has $h(a)=h_*$; for example, this follows by varying its old class
mass in either direction at the interior minimizing mass vector.
This proves the claim.

For each minimizing $W$, write $T_z,C_z$ for the respective rooted
densities at $z$. Varying the underlying probability measure by the
density $1+u f$, for arbitrary bounded mean-zero $f$ and both signs
of small $u$, shows that
\[
 3\lambda T_z+4b C_z=3\lambda T(W)+4b C_b(W)
 \quad\text{for almost every }z .
\]
Every varied probability space is atomless and can be represented
on the unit interval. Put $a_i(z)=12\int_{V_i}W(z,x)\,dx$.
Replace all non-root edges in each rooted density by those of $W_*$.
The error is $O(\|W-W_*\|_1)$ uniformly in $z$, by telescoping over
the non-root edges and bounding all remaining factors by one.
After this replacement the rooted weighted sum at $\lambda_0$ is
exactly $h(a(z))$. Hence $h(a(z))\to h_*$ uniformly outside null
sets. By the claim and compactness of $[0,1]^{12}$ the distance from
$a(z)$ to the nearest row of $R$ is uniformly $o(1)$ there.

Reassign each vertex to the class of its nearest row. Global $L^1$
convergence shows that the reassigned partition differs from the
original on a set of measure $o(1)$. Because $R$ is binary, each
remaining row now differs in $L^1$ by $o(1)$ from its designated row,
uniformly outside a null set. The first derivative per edge of the
objective is
\[
 D(x,y)=3\lambda\int W(x,z)W(y,z)\,dz
   -4b\iint (1-W(x,u))(1-W(u,v))(1-W(v,y))\,du\,dv .
\]
The row estimates and global $L^1$ convergence approximate this
quantity uniformly for almost all pairs in each specified pair of
classes by its value in $W_*$ at $\lambda_0$. Write
$B=J_{12}-R$. The matrix of the limiting derivatives is
$3\lambda_0 R^2/12-4b_0 B^3/144$. Direct multiplication gives its
values $1/15,1/3$ on the blue pairs and $-1/15,-1/3$ on the red pairs.
For a minimizer, the derivative is nonnegative wherever $W<1$ and
nonpositive wherever $W>0$, by testing small measurable symmetric
variations in the two feasible directions. Thus all pairs of classes
are eventually frozen to their specified extremal colours, including
pairs within a class. The minimizing graphon is exactly a blow-up of
$R$ with each mass tending to $1/12$.

It remains to optimize the vertex masses on this twelve-part graph. Index the parts by $(i,\sigma)$, where $i$ is a vertex of $H=C_5\sqcup K_1$ and $\sigma\in\{-1,1\}$. Write $x_{i,\sigma}$ for their masses, $s_i=x_{i,+}+x_{i,-}$, $r_i=x_{i,+}-x_{i,-}$, and $M=J-2A(H)$, where $J$ is the six-by-six all-ones matrix. The value of the red graphon on a pair of classes is $(1-\sigma\tau M_{ij})/2$. Put $e=Mr$; the degree on $(i,\sigma)$ is $(1-\sigma e_i)/2$. In particular
\[
 p=\frac12-\frac12 r^{\mathsf T}Mr,\qquad
 \int d^2=\frac14-\frac12 r^{\mathsf T}Mr+\frac14\sum_i s_i e_i^2 .
\]
Seidel switching preserves the parity on triples. Thus $o(W)=6L(s)$, in the notation of the preceding density-boundary argument. The identity $4T=o(W)-3p+6\int d^2$ now gives
\[
 T=\frac32 L(s)-\frac38r^{\mathsf T}Mr+\frac38\sum_i s_i e_i^2
 \leq \frac{5}{72}+C\|r\|_2^2
\]
for an absolute constant $C$. All three forbidden induced densities are zero for every choice of masses. The four-vertex identity in the preceding section consequently shows that $I=C_b+2T/3-1/8$ satisfies
\[
 I\geq\frac18\int_{[0,1]^2}(S^2+D^2)
 =\frac18\sum_i s_i e_i^2\geq c\|r\|_2^2
\]
with an absolute $c>0$ whenever $s_i\geq1/12$ for all $i$. Indeed $M$ is invertible: direct multiplication gives $(M-I_6)^2=5I_6$. For $\delta=2(2-\lambda)/3-\lambda>0$, the objective is therefore at least
\[
 \frac{2-\lambda}{8}-\delta\frac{5}{72}
 +\bigl((2-\lambda)c-\delta C\bigr)\|r\|_2^2.
\]
For $\lambda$ sufficiently close to $4/5$ from below, equality is possible only for $r=0$ and $L(s)=5/108$. The unique maximizing six weights are all $1/6$, so every part then has mass $1/12$. The displayed bound with $r=0$ equals $(17-\lambda)/108$.

This proves the asserted interval by contradiction along arbitrary
sequences approaching $4/5$ from below.

\subsection{The exact right derivative at the endpoint}

Write $f(t)=\min_{T=t}C_b$ and $t_*=5/72$. Then
\[
 f'_-(t_*)=-\frac23,\qquad f'_+(t_*)=-\frac{11}{18}.
\]
We prove the right derivative by establishing local optimality in cut
distance for every fixed $\lambda$ with $22/29<\lambda<4/5$.

For any such weight, define $h_\lambda(a)$ and $h_{\lambda,*}$ as in
the rooted argument above, using this weight in place of $4/5$. The
following finite inequality is the only extra computational input.
For $\lambda_c=22/29$, one has $h_{\lambda_c}(a)\geq h_{\lambda_c,*}$
throughout the unit cube. Indeed, putting $B=J_{12}-R$ and writing
$\mathbf1$ for the all-ones vector gives
\[
 h_\lambda(a)=\frac{3\lambda}{144}\,a^{\mathsf T}Ra+
 \frac{4(2-\lambda)}{1728}
 (\mathbf1-a)^{\mathsf T}B^2(\mathbf1-a).
\]
Set $H'=11R+2B^2$. At the critical weight the desired inequality,
multiplied by $696$, reads
\[
 a^{\mathsf T}H'a-144\sum_i a_i+482\geq0.
\]
Here is an exact finite verification, implemented by
\texttt{verify\_icosahedral\_tangent.py} in the accompanying sources.
Take a point where the quadratic attains its minimum and let $F$
be its set of coordinates strictly between zero and one.
The principal matrix $Q=H'[F,F]$ must be positive semidefinite.
All diagonal entries equal $12$ and all off-diagonal entries belong to
$\{8,11,15\}$. Discard every $F$ containing a pair with entry $15$.
Enumerating the $2^{12}$ possible $F$ leaves respectively $1,12,36,20$
sets of sizes $0,1,2,3$ and no larger ones. Their nonempty determinants
are respectively $12$, $23$ or $80$, and $448$. For each remaining $F$,
let $U$ run through the subsets of its complement, indicating the
coordinates fixed to one. Stationarity gives $Q a_F=g$, where
$g_i=72-\sum_{j\in U}H'_{ij}$. For $D=\det Q$ and
$v=\operatorname{adj}(Q)g$, retain the face if $0<v_i<D$ on $F$.
The numbers retained in the four dimensions are
$4096,5340,2940,260$. On each retained face the program checks the
integer inequality
\[
 D\left(482-144|U|+\sum_{i,j\in U}H'_{ij}\right)-v^{\mathsf T}g\geq0.
\]
This is exactly the value of the quadratic times $D$, using stationarity.
The empty determinant is one. Equality occurs only at the twelve old
rows. These tests exhaust all possible minima.

Interpolation between $\lambda_c$ and $4/5$ now gives the strict rooted
inequality away from the twelve rows for every $\lambda$ in the open
interval. At $\lambda_c$ the edge derivatives on blue pairs are
nonnegative and those on red pairs are nonpositive. This follows from
the same matrix formula as above: the pairs
$((R^2)_{ij}/12,(B^3)_{ij}/144)$ are $(1/3,11/72)$ or $(1/2,13/72)$
on blue pairs and $(0,5/72)$ or $(1/6,7/72)$ on red pairs.
Consequently for every weight in the open interval all edge signs are
strict. The finite mass optimization is also valid locally throughout
this interval. With the notation of the preceding proof let
$Z=\sum_i s_i e_i^2$ and $m=\min_i s_i$. Since $M$ has eigenvalues
$1\pm\sqrt5$,
\[
 |r^{\mathsf T}Mr|=|e^{\mathsf T}M^{-1}e|
 \leq\frac{Z}{m(\sqrt5-1)}.
\]
Thus $T\leq t_*+(3/8)(1+[m(\sqrt5-1)]^{-1})Z$, while $I\geq Z/8$.
At $m=1/6$ and $\lambda=22/29$ we have $b/\delta=18>
3(1+6/(\sqrt5-1))$. This strict inequality persists for $m$ close
to $1/6$ and all the larger weights in question, since $b/\delta$
increases to infinity. It follows that $W_*$ minimizes the objective
among these nearby weight vectors.

We justify the resulting local optimality over arbitrary graphons.
Fix $\lambda\in(22/29,4/5)$ and consider any sequence $W_n$ tending in
cut distance to $W_*$. Use the balanced comparison partition and the row
profiles $a(z)$ as in the preceding proof. Choose a fixed $\tau>0$ so
small that if all rows are within $2\tau$ in $L^1$ of their designated
template rows and the global $L^1$ error is $o(1)$, then the edge
derivatives have the strict template signs. Such a $\tau$ exists by the
displayed formula for the edge derivative, telescoping its three factors,
and the strict inequalities on the finite matrix. Call a vertex
exceptional if its profile is at normalized $\ell^1$-distance at least
$\tau$ from every template row. The exceptional mass $m_n$ tends to zero.
On these profiles the rooted polynomial is at least $h_{\lambda,*}+g$
for some fixed $g>0$ by compactness.

Removing the exceptional vertices and renormalizing weakly decreases the
objective for all sufficiently large $n$. To verify this, give their
class mass $u\in[0,m_n]$ while keeping the conditional measures on both
classes fixed. If $m_n=0$ there is nothing to remove. For these
reweighted measures the total variation change is at most $m_n$, so all
rooted densities change by $O(m_n)$ uniformly in the root and $u$.
Before reweighting, replacing the non-root edges by the template
approximates the rooted score by $h_\lambda(a(z))$ with uniform error
$o(1)$. The conditional mean score on exceptional roots is therefore
at least $h_{\lambda,*}+g-o(1)$, while the mean on remaining roots is
$h_{\lambda,*}+o(1)$, uniformly in $u$. The latter follows from
convergence of the original global densities and $m_n=o(1)$. The
derivative of the objective with respect to $u$ is the former
conditional mean minus the latter. This proves the assertion.

Reassign the remaining vertices to their nearest template rows. This
reassignment moves $o(1)$ mass from the original comparison classes,
since the global $L^1$ error tends to zero and different rows have fixed
positive distance. After removal and reassignment each row has $L^1$
error at most $\tau+o(1)$ and the class weights tend to $1/12$.
Interpolate linearly, block by block and simultaneously, to the
prescribed binary colours. The same row bounds hold along the
interpolation, so the strict signs of all edge derivatives show that
this change weakly decreases the objective. The mass-vector inequality
above then bounds the objective below by its value at $W_*$. This holds
eventually along every such sequence and proves the claimed local
optimality.

Finally insert a small red probability on a single blue pair of
distinct classes with the displayed values $(1/3,11/72)$. The increase
in $T$ has positive first derivative. Dividing the changes in $C_b$
and $T$ gives limiting slope $-(4\cdot11/72)/(3\cdot1/3)=-11/18$,
so the upper right Dini derivative of $f$ is at most $-11/18$.
This construction and the supporting four-vertex inequality imply
$f(t)\to f(t_*)$ as $t\downarrow t_*$. Constrained minimizers therefore
converge in cut distance to $W_*$, by compactness and uniqueness at
$(t_*,f(t_*))$. Local optimality gives
$f(t)-f(t_*)\geq-\lambda(t-t_*)/(2-\lambda)$ for all $t>t_*$
sufficiently close to $t_*$. Letting $\lambda\downarrow22/29$ gives
the matching lower right Dini derivative.

\subsection{The first improvement on constant graphons as $\lambda\downarrow0$}

Let $f_\lambda(q)=\lambda(1-q)^3+bq^4$ and let $q_0$ minimize this function on $[0,1]$. As $\lambda\downarrow0$,
\begin{equation}\label{eq:c4-small}
 c_\lambda(K_3,C_4)
 = f_\lambda(q_0)-\left(\frac{(3/8)^{1/3}}8+o(1)\right)\lambda^{7/3}.
\end{equation}

To obtain the lower bound, set $U=1-W$, $q=\int U$, $Z(x,y)=\int U(x,z)U(z,y)\,dz$ and $s=\int Z\geq q^2$. Viewing $U$ and $Z$ as random variables on the unit square, we have
\[
 T=1-3q+(3-q)s-\operatorname{Cov}(U,Z),\qquad C_b=s^2+\operatorname{Var}(Z).
\]
Since $\operatorname{Var}(U)\leq q(1-q)$, Cauchy--Schwarz and completion of the square give
\[
 \lambda T+b C_b\geq
 f_\lambda(q)-\frac{\lambda^2}{4b}q(1-q).
\]
Here we used that $\lambda(3-q)s+bs^2$ is increasing for $s\geq0$. The constant-graphon minimizer satisfies $4bq_0^3=3\lambda(1-q_0)^2$ and hence $q_0\sim(3\lambda/8)^{1/3}$. The corrected polynomial on the right is strictly convex; its minimizer $q_*$ satisfies
\[
 4bq_*^3=3\lambda(1-q_*)^2+\frac{\lambda^2}{4b}(1-2q_*).
\]
For all sufficiently small $\lambda$ the minimizer lies in $(0,1)$ by the signs of the two endpoint derivatives. This equation first gives $q_*=O(\lambda^{1/3})$ and then $q_*\sim q_0$. Using $f_\lambda(q_*)\geq f_\lambda(q_0)$ proves the lower bound in~\eqref{eq:c4-small}.

For the upper bound let $m$ be a nearest integer to $2b/\lambda$, and let $d$ be a nearest integer to $\log(1-q_0)/\log(1-1/m)$. Take the uniform graphon on $\{1,\ldots,m\}^d$ in which strings are adjacent in red if they differ in every coordinate. It has constant red degree $p=(1-1/m)^d$ with $q=1-p=q_0+O(\lambda)$ and $d\sim mq_0$. The one-coordinate red operator has eigenvalues $1-1/m$ and $-1/m$ with multiplicities $1$ and $m-1$. Tensoring $d$ times and taking third and fourth spectral moments gives
\[
 T=p^3\bigl(1-(m-1)^{-2}\bigr)^d,\qquad
 C_b=q^4+p^4\left[\bigl(1+(m-1)^{-3}\bigr)^d-1\right].
\]
For the second identity, complementing a regular graphon replaces the constant eigenvalue $p$ by $q$ and negates all the others. Consequently the difference between the objective and $f_\lambda(q)$ is
\[
 -(1+o(1))\lambda d/m^2+(1+o(1))b d/m^3
 =-(1+o(1))\frac{\lambda^2q_0}{4b}.
\]
Finally $f_\lambda'(q_0)=0$ and $f_\lambda''=O(\lambda^{2/3})$ between $q$ and $q_0$, so $f_\lambda(q)-f_\lambda(q_0)=O(\lambda^{8/3})$. This proves~\eqref{eq:c4-small}.

This also gives the first correction term at the opposite end of the fixed-triangle density boundary. If $\beta(t)=\min\{t(C_4,1-W):t(K_3,W)=t\}$ and $q=1-t^{1/3}$, then
\[
 \beta(t)=q^4-\left(\frac49+o(1)\right)q^7\qquad(t\uparrow1).
\]
For the lower bound, choose $\lambda$ by $\lambda/b=4q^3/[3(1-q)^2]$, so that $q=q_0$. The proof of~\eqref{eq:c4-small} gives $c_\lambda=f_\lambda(q)-(1+o(1))\lambda^2q/(4b)$. Subtract $\lambda t$ and divide by $b$.

For the matching upper bound choose an integer $m\sim3/(2q^3)$. The red triangle density in one full Hamming coordinate is $a=(1-1/m)(1-2/m)$. Take $d=\lfloor\log t/\log a\rfloor$, so $d\sim mq$, and use $d$ full coordinates and one partial coordinate. Its red kernel is one on distinct symbols and $1-u$ on equal symbols. As $u$ ranges from zero to one, the triangle density of the product varies continuously between $a^d$ and $a^{d+1}$, so choose $u$ to attain $t$ exactly. Write $q_W$ for the blue degree of this product. The partial coordinate has eigenvalues $1-u/m$ and $-u/m$ with multiplicities $1$ and $m-1$; its contributions to the nonconstant third and fourth moments are $O(m^{-2})$ and $O(m^{-3})$, respectively. The same product formula used above, with $d\to\infty$, gives
\[
 t=(1-q_W)^3-(1+o(1))d/m^2,\qquad C_b=q_W^4+(1+o(1))d/m^3.
\]
Thus $q_W=q-(1+o(1))d/(3m^2)$, which gives
$C_b=q^4-(1+o(1))4q^4/(3m)+(1+o(1))q/m^2=q^4-(4/9+o(1))q^7$.

\subsection{The fractional part of any minimizer}

For any $0<\lambda<2$, the set $\{(x,y):0<W(x,y)<1\}$ is triangle-free almost everywhere in every $\lambda$-optimal graphon for $(K_3,C_4)$. To see this put $F=\mathbf 1_{\{\delta\leq W\leq1-\delta\}}$ for $0<\delta<1/2$. Lift the graphon to the product of its probability space with a uniform sign $s\in\{-1,1\}$, replacing $W(x,y)$ by $W(x,y)-\varepsilon st F(x,y)$ on a pair $((x,s),(y,t))$. For $0<\varepsilon\leq\delta$ this is a graphon. Averaging the independent vertex signs in a cycle expansion kills every nonempty proper subset of its edges, since some vertex has odd degree in that subset. Thus the difference in objective is exactly
\[
 -\lambda\varepsilon^3t(K_3,F)+b\varepsilon^4t(C_4,F).
\]
Optimality for all small $\varepsilon$ forces $t(K_3,F)=0$. Send $\delta\downarrow0$ and apply monotone convergence. Mantel's theorem shows that at least half the square is $\{0,1\}$-valued in any such minimizer.

\section{The range of the balanced multiplicity constant}

\medskip\noindent\textbf{Every algebraic degree occurs.}
Let $P_i$ denote the path on $i$ vertices. For every $n\ge 2$, the number $c(P_n,P_{n+1})$ has algebraic degree $n$ over $\mathbb Q$, and its normal closure has Galois group $S_n$. In particular these constants admit no expression by radicals for $n\ge5$.

Indeed, let $\alpha>1$ solve $\alpha^n=\alpha+1$. Then $p=\alpha^{-n}$ and $q=\alpha^{-(n-1)}$ sum to one, and $p^{n-1}=q^n$. Both paths are Sidorenko, so the formula of Moss and Noel \cite[Theorem 1.8]{MN} gives
\[
 c(P_n,P_{n+1})=2\alpha^{-n(n-1)}.
\]
Selmer's irreducibility theorem \cite{Selmer} gives $[\mathbb Q(\alpha):\mathbb Q]=n$. Let $c$ denote the displayed constant. Any embedding of $\mathbb Q(\alpha)$ into $\mathbb C$ fixing $\mathbb Q(c)$ sends $\alpha$ to a root $\beta$ with $|\beta|=\alpha$. Then $|1+\beta|=|\beta|^n=1+|\beta|$, forcing $\beta=\alpha$. Separability gives $\mathbb Q(c)=\mathbb Q(\alpha)$. Nart and Vila \cite{NV} proved that the splitting field of $X^n-X-1$ has Galois group $S_n$; see \cite{Conrad} for both theorems and references. Degree one also occurs, for example for $(K_2,K_2)$.

\medskip\noindent\textbf{An envelope for the spectrum.}
Among all pairs of graphs with at least one edge each and $\max(e(H_1),e(H_2))=m$, the largest possible value of $c(H_1,H_2)$ is $2p_m$, where $p_m\in(0,1)$ solves $p_m=(1-p_m)^m$. To see the upper bound, give the colour of the smaller graph density $p_m$ in a constant graphon. Both copy densities are then at most $p_m$. Equality holds for $(K_2,P_{m+1})$ by the same Sidorenko-pair formula. As $p_m\downarrow0$, and as there are only finitely many graphs with bounded edge count up to isolated vertices, the only accumulation point of the spectrum is zero. The strictly decreasing sequence $2p_m$ shows that zero does occur as an accumulation point.

\medskip\noindent\textbf{Finite-parameter certificates.}
Conjecture 6.4 of \cite{MN} holds whenever the dual optimum has a certificate of finite-step graphons. No algebraicity assumption on their part sizes or edge weights is required. To see this, write $x(W)=(t(H_1,W),t(H_2,1-W))$. The dual formulation says that $c/2$ is the minimum of $\max(x_1,x_2)$ over the convex hull of these density vectors. Fix the number of steps in each graphon of an optimal mixture. The coordinates of its mean density vector are polynomial functions, with integer coefficients, of the parts' measures, the block edge weights and the mixing proportions. The constraints on these parameters are polynomial over $\mathbb Q$. Minimizing the maximum over this family gives precisely $c/2$: every point in the family is feasible and an optimal mixture belongs to it. The Tarski--Seidenberg theorem \cite{BCR} implies that the endpoints of the resulting semialgebraic subset of $\mathbb R$ are real algebraic numbers.

The same argument covers finite-state recursive blow-ups of arbitrary depth. A type $i$ has at least two child parts with positive proportions $p_{ia}$ summing to one, a selected child type $\tau(i,a)$ in each part, and arbitrary constant edge weights between different parts. The rule repeats within each part. Constant graphons are also allowed as terminal types. Two independent points eventually separate or reach a terminal type almost surely, since for each nonterminal type $\sum_a p_{ia}^2<1$ and there are finitely many types. Thus the rule defines a graphon. For each fixed graph $H$ on $v\ge2$ vertices, condition on the parts of its vertices at the first level. Assignments using two or more parts have contributions polynomial in the parameters and the smaller induced subgraph densities in the child types. If all $v$ vertices use one part, the contribution is linear in the child densities for $H$ itself. Hence the unknown vector $z_i=t(H,W_i)$ on the nonterminal types satisfies $(I-A_v)z=b$ with
\[
 (A_v)_{ij}=\sum_{a:\,\tau(i,a)=j}p_{ia}^v.
\]
The row sums are strictly below one. Induction on $v$ and Cramer's rule therefore express each density as a rational function in the parameters, including the terminal edge weights. Complementing every edge weight gives the same conclusion for the other colour. The parameter space and the image of the objective remain semialgebraic over $\mathbb Q$. Consequently a dual optimum realized by a finite mixture of graphons from these recursive constructions has algebraic value.

\medskip\noindent\textbf{An unconditional family.}
Conjecture 6.4 holds if one target is a matching and the other is any disjoint union of cliques. At a fixed edge density the same complete multipartite graphon minimizes every clique density by Reiher's clique density theorem \cite{Reiher}. It has finitely many parts for every edge density below one; at density one use the constant graphon. Replacing the union-of-cliques colour by this graphon preserves the complementary matching density, which is a power of its edge density, and can only lower the product of the clique densities. Apply this replacement to each graphon in an optimal dual mixture. The resulting finite-step mixture is still optimal, so the preceding criterion applies.

\section{A multicolour family with an exact rational answer}

For $r$ colours use weights $\lambda_i\ge0$ summing to $r$, maximizing over weights the minimum weighted sum of the $r$ copy densities in graphons $W_i$ with $\sum_iW_i=1$. By the finite-dimensional minimax theorem, this balanced constant $c_r$ is $r$ times the least maximum coordinate in the convex hull of the feasible density vectors. Compactness gives attainment. A mixture with at most $r$ terms suffices: a minimizer lies on a supporting face of dimension at most $r-1$ (if the affine span is smaller, use that span), so Carath\'eodory's theorem applies on the face.

Take one target $K_s$ ($s\ge3$) and $m=r-1$ targets $K_2$. For $j\ge s-1$ set
\[
 (x_j,y_j)=\left(\frac1{mj},\,\prod_{i=1}^{s-1}(1-i/j)\right).
\]
Join consecutive points in order, with $(0,1)$ as the limiting endpoint. Then $c_r(K_s,K_2,\ldots,K_2)$ is $r$ times the common coordinate where this polygonal line meets $x=y$. In particular, every such constant is rational.

To prove the formula, let $p$ be the edge density of the clique colour. The mean of the other edge densities is $x=(1-p)/m$, and their maximum is at least $x$. Conversely, dividing the complementary graphon equally among these colours makes every one of their densities exactly $x$. Thus one may minimize $\max(x,y)$ over the convex hull of the projected vectors $(x,t(K_s,W))$. The linear clique-density theorem of Bollob\'as \cite{Bollobas} identifies this hull with the closed convex hull of the vectors from balanced complete $j$-partite graphons. The ones with $j\le s-1$ have $y=0$. On $0\le x\le 1/(m(s-1))$, the function $\prod_{i=1}^{s-1}(1-imx)$ is decreasing and convex: each term in its second derivative is nonnegative. Its sampled points, joined consecutively and then extended horizontally for larger $x$, thus give the lower boundary of the hull. The minimum occurs at its intersection with the diagonal. A mixture of the two Tur\'an graphons bracketing that intersection is an explicit certificate.

In particular, for every $r\ge3$,
\[
 c_r(K_3,K_2,\ldots,K_2)=\frac{2r}{4r-1}.
\]
Here the mixture uses three parts with probability $9/(4r-1)$ and two parts otherwise. For $r=2$ the adjacent part counts are three and four instead, giving $c(K_3,K_2)=10/17$.

\section{A triangle against two-edge matchings}

Let $M=2K_2$ be the two-edge matching. For two colours the exact value is
\[
 \boxed{c(K_3,M)=\frac{32-2\sqrt{13}}{81}}.
\]
An optimal dual mixture uses the balanced complete tripartite graphon and a second complete tripartite graphon with unequal parts. With three or more colours the corresponding problem has a single extremal certificate. Specifically, if $m=r-1\ge2$, let $a$ be the unique root in $(9/20,1/2)$ of
\[
 6a^2(1-2a)=\frac{(6a^2-4a+1)^2}{m^2}.
\]
Then $c_r(K_3,M,\ldots,M)=6r a^2(1-2a)$, witnessed by a complete tripartite triangle colour with part sizes $(a,a,1-2a)$ and equal division of its complement among the remaining colours.

\medskip\noindent\emph{Proof.}
Write $x$ for the edge density outside the triangle colour, $X=x^2$, and $y$ for the triangle density. If the $m$ other colours have edge densities $p_i$, their matching densities are $p_i^2$. Their mean is at least $X/m^2$, attained by dividing the complementary graphon equally. Thus in the mixed problem we minimize $\max(\mathbb E[X]/m^2,\mathbb E[y])$.

For $1/3\le x\le1/2$, Fisher's triangle density theorem on this interval \cite{Fisher,Reiher} gives the sharp lower boundary parametrized by
\[
 x(a)=6a^2-4a+1,\qquad y(a)=6a^2(1-2a),\qquad 1/3\le a\le1/2.
\]
These are precisely the densities of the complete tripartite graphons above. In the $(X,y)$-plane the slope at an interior parameter $a$ is $-t(a)=-3a/(2x(a))$. We claim that whenever
\[
 a_*=(\sqrt{13}-1)/6\le a<1/2,
\]
the tangent line $L_a(X)=y(a)-t(a)(X-x(a)^2)$ is a global lower bound for $y$.

Indeed, the sign of the second derivative $d^2y/dX^2$ on this branch is the sign of $6a^2-1$, as follows by differentiating $-3a/(2x(a))$. The right portion $a\ge1/\sqrt6$ is convex and contains $a_*$. Its tangents lie below it. On the remaining concave portion, it suffices to check its left endpoint, since the other endpoint belongs to the convex portion. At $a=1/3$ the point is $(1/9,2/9)$, and direct expansion gives
\[
 2x(a)\bigl(2/9-L_a(1/9)\bigr)=\frac49(3a-1)^3(3a^2+a-1)\ge0.
\]
There is equality at $a=a_*$. For $0\le x\le1/3$, Goodman's elementary density bound \cite{Goodman} gives $y\ge(1-x)(1-2x)$, with equality at $x=1/3$. Indeed for a graphon of edge density $p=1-x$ and degrees $d(u)$, the common-neighbor mass of $u,v$ is at least $d(u)+d(v)-1$; multiplying by the edge weight and integrating yields $y\ge2p^2-p$. The difference $(1-x)(1-2x)-L_a(x^2)$ is decreasing for $x\le1/3$, since its derivative is $-3+(4+2t(a))x$ and $t(a)\le 9/4$. Hence the check at $1/3$ suffices here too. For $x\ge1/2$, the descending tangent lies below zero by the check at $x=1/2$. This proves the global bound.

For $m=1$, use the tangent at $a_*$. It touches both the point $(1/9,2/9)$ and $(x(a_*)^2,y(a_*))$. These points are on opposite sides of the diagonal: at the latter point $x(a_*)^2-y(a_*)=(220-61\sqrt{13})/9>0$. Their segment therefore attains the diagonal lower bound imposed by the tangent. Since $t(a_*)=(3+\sqrt{13})/4$, the common coordinate is $(2+t(a_*))/(9(1+t(a_*)))$. Doubling gives the displayed value.

For $m\ge2$, $y(a)$ decreases strictly and $x(a)^2$ increases strictly on $(1/3,1/2)$. At $a=9/20$ one has $y(a)>x(a)^2/4$, while $y(1/2)=0$. The balancing equation therefore has a unique root in the claimed interval. Since $9/20>a_*$, its tangent is globally valid. Its point of contact already satisfies $y=X/m^2$, so the single graphon attains the lower bound.\hfill$\square$

\medskip\noindent\textbf{Different matching sizes.}
More generally, take the $r$ targets $K_3,e_1K_2,\ldots,e_{r-1}K_2$ with all $e_i\ge2$. Apart from $r=2$, $e_1=2$, treated above, there is a unique $a\in(9/20,1/2)$ satisfying
\[
 \sum_{i=1}^{r-1} y(a)^{1/e_i}=x(a),
 \qquad c_r(K_3,e_1K_2,\ldots,e_{r-1}K_2)=r y(a).
\]
In particular this determines $c(K_3,eK_2)$ for every $e\ge2$. For existence and uniqueness, the left side decreases strictly while the right side increases. At $a=9/20$ the left side is at least $2\sqrt{y(a)}$ if $r\ge3$, and at least $y(a)^{1/3}$ if $r=2$; both exceed $x(a)$. At $a=1/2$ the left side is zero.

For the proof, fix this root and write $x_0=x(a)$, $y_0=y(a)$, $t=t(a)$ and $q_i=y_0^{1/e_i}$. Splitting the complement in proportions $q_i/x_0$ gives every target density $y_0$, proving the upper bound. For an arbitrary colouring, write $p_i$ for the matching colours' edge densities and $x=\sum_i p_i$. Choose the positive weights $w_i=2tx_0/(e_i q_i^{e_i-1})$. The convexity of $z\mapsto z^{e_i/2}$ applied at $z=q_i^2$ gives
\[
 \sum_iw_i(p_i^{e_i}-q_i^{e_i})
 \ge tx_0\sum_i\frac{p_i^2-q_i^2}{q_i}
 \ge t(x^2-x_0^2),
\]
where the second step is Cauchy--Schwarz and $\sum_i q_i=x_0$. Adding the tangent bound $y-y_0\ge-t(x^2-x_0^2)$ proves that the weighted sum with weight one on the triangle and $w_i$ on the matchings is minimized by this construction. Rescaling the weights to sum to $r$ proves the formula.

\appendix
\section{Reproducing the certificates}
From the extracted source directory, run the following with Python~3.8
or later and the standard library. Leave assertions enabled.
\begin{verbatim}
python3 certificate/verify_lower.py
python3 certificate/verify_k4_upper.py
python3 certificate/verify_c4_upper.py
python3 certificate/verify_icosahedron.py
python3 certificate/verify_icosahedral_tangent.py
\end{verbatim}
The first program reads \texttt{flag\_squares.json} beside the script.
It enumerates $2^{21}$ labelled graphs. The other programs use embedded
data. The last two verify the local statements about the icosahedron.

The following rational enclosures permit comparison across
implementations. The left coefficient is the red weight of the lower
certificate. The final column rounds the exact upper value upward by
less than $10^{-10}$; the upper verifiers print the full fractions.
\begin{center}
\begin{tabular}{@{}lccc@{}}\toprule
Blue graph & Red weight & Certified lower endpoint & Upper endpoint\\
\midrule
$K_4$ & $26049861/25000000$ & $1052678019342729/10^{16}$ & $2443/23203$\\
$C_4$ & $14930603/20000000$ & $39460258323416479/(2625\cdot10^{14})$ & $7295/48482$\\
\bottomrule\end{tabular}
\end{center}

For an independent lower-bound implementation, encode a red edge $i<j$
by bit $\binom j2+i$, numbering vertices from zero. After stripping
the root--root bits, use the smallest integer code under permutations
of the additional vertices to name a flag. Number the distinct
representatives in increasing order from zero. Average the residual
from Section~\ref{sec:cert} over all $7!$ permutations of each host.
This gives the supplied program's orbit average because each labelling
occurs with multiplicity $|\operatorname{Aut}(J)|$. Residuals become
integers after multiplication by $10^{16}$. Cross-checks include the
$1,044$ host orbits, $682$ square factors for $K_4$, and $552$ for $C_4$.
For the two 36-part upper witnesses one may independently sum the blue
cycle product over all $36^4$ ordered part assignments, including repeats.

\paragraph{A one-parameter check on the four-clique scale.}
A simpler construction gives $c(K_3,K_4)<0.105335$ with one graphon.
Keep the 27 Schl\"afli parts equal with the same between-part colours as
in Section~\ref{sec:cert}. Inside each part place a regular triangle-free
blue graphon of density $q\in[0,1/2]$, for instance a balanced bipartite
graphon with cross-density $2q$. Its red triangle density is
$1-3q+3q^2$. Classifying the sampled vertices by coincidences of parts gives
\[
 x(q)=\frac{41-33q+3q^2}{729},\qquad
 y(q)=\frac{960+960q+48q^2}{19683}.
\]
For $x$, the three, two and one distinct-part cases have respective
numerators $10$, $30(1-q)$ and $1-3q+3q^2$. For $y$, the four-distinct
case gives $960$, a single repeated pair gives $6\cdot16\cdot10q$
using the degree and adjacent codegree of the base graph, and two
repeated pairs give $3\cdot16q^2$. The other terms require an internal
blue triangle. At the smaller root of $33q^2-1851q+147=0$, we have
$x(q)=y(q)$, so $2x(q)=0.1053347271\ldots$ bounds every weight.

\end{document}